\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{opmaintheorem}{Theorem}

\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Frob}{Frob}

\DeclareMathOperator{\Alt}{Alt}

\newcommand{\Schur}{\mathbb S}

\newcommand{\C}{\mathbb C}

\newcommand{\OO}{\mathcal O}

\newcommand{\Ht}{\widetilde H}

\DeclareMathOperator{\Hilb}{Hilb}
\newcommand{\Sn}{\mathfrak S}

\newcommand{\one}{\mathbf 1}
\newcommand{\ct}{\operatorname{CT}}

\newcommand{\RHom}{\mathbf R\operatorname{Hom}}
\newcommand{\RG}{\mathbf R\Gamma}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\bw}{\bigwedge}
\newcommand{\bS}{\mathfrak S}

\newcommand{\bK}{\mathcal K}
\newcommand{\bW}{\mathcal W}

\newcommand{\NN}{N^+}
\newcommand{\trr}{\operatorname{Tr}}
\newcommand{\Comm}{\operatorname{Comm}}

\hypersetup{pdftitle={The Theta coinvariant conjecture and Vandermonde generation in superspace},pdfauthor={Eren Ercan}}
\title[The Theta coinvariant conjecture]{The Theta coinvariant conjecture and Vandermonde generation in superspace}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{27 December 2026}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\hypersetup{pdftitle={The Theta coinvariant conjecture and Vandermonde generation in superspace},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
We prove the Theta coinvariant conjecture of D'Adderio, Iraci and Vanden Wyngaerd at independent $q,t$. The Vandermonde determinant generates every harmonic in two commuting and two anticommuting alphabets. In exterior degrees $p,f$ with $p+f<n$ this gives an operator span of character $\Theta_{e_p}\Theta_{e_f}\nabla e_{n-p-f}$ at every symmetric-group label. We give sharp bounds on the orders of the operators. In any number of ordinary alphabets this proves generation on all row partitions with third part at most two, and at most three in the alternating component. For column weights with no vanishing nonempty subsum we obtain the restricted character and generation from one polynomial. At unit weights on $2k+1$ labels, taking one coefficient in exterior degrees $(k,k,k)$ identifies the alternating component with the ordinary $q,t$-Catalan space on $k$ labels. For more exterior alphabets of total degree below $n$, the proposed product of Theta operators holds exactly when at most two degrees are positive. We compute the missing hook multiplicity and classify the weights on every subset of exterior rows that preserve the multigraded dimensions for fixed ordinary weights.
\end{abstract}
\maketitle\enlargethispage{17pt}
\begingroup
\setcounter{tocdepth}{1}\small
\vspace*{-14pt}\tableofcontents\vspace*{-8pt}
\endgroup
\begin{center}\small
\renewcommand{\arraystretch}{1.025}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
Result & Conclusion & Proof\\\midrule
Theorem~\ref{full} & The Theta coinvariant conjecture at independent $q,t$ & \S\ref{sec:remaining}\\
Theorem~\ref{generate} & Vandermonde generation and sharp operator orders & \S\ref{sec:curves}\\
Theorem~\ref{curvetest} & Injective substitution on polynomial curves & \S\ref{sec:curves}\\
Theorem~\ref{catalan} & The $q,t$-Catalan space on $2k+1$ labels in degree $(k,k,k)$ & \S\ref{sec:curves}\\
Theorem~\ref{theta} & Relative character for the first odd row & \S\ref{sectheta}\\
Theorems~\ref{inj}, \ref{ext} & Determinant relations and vanishing of positive Ext & \S\S\ref{eval}--\ref{secext}\\
Theorem~\ref{tsheaf} & A sheaf of ideals and Schur Delta characters & \S\ref{secsheaf}\\
Theorem~\ref{omissions} & Arbitrary horizontal skews & \S\ref{sec:omissions}\\
Theorem~\ref{boundary} & The precise range of the product of Theta operators & \S\ref{sec:boundary}\\
Theorems~\ref{rigidity}, \ref{allweights} & Independent moment weights at every exterior order & \S\S\ref{sec:rigid}, \ref{sec:allweights}\\
\bottomrule
\end{tabularx}
\end{center}
\clearpage\section{Diagonal coinvariants in four gradings}

Let $A=\C[x,y]\otimes\Lambda(\phi)$ and $A_n=A^{\otimes n}$, with the usual tensor signs. Write $g(i)$ for $g\in A$ in position $i$. Introduce one more exterior row $\theta$ and put
\begin{equation}\label{rel}
 D_n=\frac{A_n\otimes\Lambda(\theta_1,\ldots,\theta_n)}
                 {(\sum_i\theta_i g(i):g\in A)} .
\end{equation}
Use subscripts $p,f$ for the $\theta,\phi$ degrees, in that order. The Frobenius characteristic in $Z$ uses $q,t$ for the degrees in $x,y$. Put $M=(1-q)(1-t)$.

\begin{maintheorem}\label{full}
Let $n\ge1$. Give the labels weights $c_i\in\C$ such that
$\sum_{i\in I}c_i\ne0$ for every nonempty $I\subseteq[n]$. In the polynomial superalgebra on two even rows and two odd rows divide by
\[
          \sum_i c_i h(x_i,y_i,\theta_i,\phi_i)
                 \qquad(h(0)=0).
\]
Write $R_n(c)$ for this quotient and $R_n$ for unit weights. In bidegree $(p,f)$ in $\theta,\phi$, respectively,
\[
   \Frob (R_n)_{p,f}=
   \begin{cases}
    \Theta_{e_p}\Theta_{e_f}\nabla e_{n-p-f},&p+f<n,\\
    0,&p+f\ge n .
   \end{cases}
\]
For $R_n(c)$ restrict this character to the stabilizer of the weights. In particular the family is locally free over the complement of the subset-sum hyperplanes.
\end{maintheorem}

The unit weights give the invariant quotient since polarization and expansion on distinct indices express all invariants in power sums. This proves the character conjecture of D'Adderio, Iraci and Vanden Wyngaerd \cite[Conjecture 8.2]{DIVpre}, including the ordinary summand at $(0,0)$ in the full series. Equation (76) there prints the terms of positive exterior degree. Iraci, Rhoades and Romero proved the purely exterior specialization \cite{IRR}. The expansion of the operator at independent $q,t$ is the theorem of Bai, Gu, Lin, Qiu and Zhang \cite[Theorem 1.4]{Bai}.

Let $N_0=\binom n2$ and
\[
  C_n(c)=\C[z_1,\ldots,z_n]/(\textstyle\sum_i c_i z_i^r:1\le r\le n).
\]
This is a complete intersection with last degree $N_0$. Let $D_c(x)$ be a nonzero homogeneous polynomial of degree $N_0$ in its inverse system, unique up to scalar. Thus every defining equation of $C_n(c)$ annihilates $D_c$ on substituting $\partial_{x_i}$ for $z_i$. For unit weights we take $D_c=\prod_{i<j}(x_j-x_i)$. For $w=y,\theta,\phi$ put
\[
              E_{w,r}=\sum_i w_i\partial_{x_i}^{\,r},\qquad r\ge1.
\]
We use the differential pairing for the even variables and the dual exterior monomial basis in the odd variables. Harmonics are the orthogonal complement of the moment ideal.

\begin{opmaintheorem}\label{generate}
In every rank and for all the weights of Theorem~\ref{full}, the harmonics of exterior degrees $p,f$ are spanned by
\begin{equation}\label{span}
 \partial_x^\nu
     \prod_{r=1}^{m-1} E_{y,r}^{b_r}
     \prod_{r\in I} E_{\theta,r}
     \prod_{r\in J} E_{\phi,r}\,D_c(x),
 \quad
 \begin{gathered}
  m=n-p,\qquad |I|=p,\quad |J|=f,\\
  I\subseteq[n-1],\qquad J\subseteq[m-1].
 \end{gathered}
\end{equation}
Here $p+f<n$, $\nu,b$ are nonnegative multi-indices and the odd products use increasing order. The roles of the two odd rows can be exchanged. For $p\ge f$ each bound on the order in a row that occurs is sharp already for unit weights, with the other bounds fixed.

In any number of ordinary rows, derivatives and higher polarizations generate the full component of every Schur type $\lambda$ with $\lambda_3\le2$. For unit weights the alternating component is generated for every $\lambda_3\le3$. On two even and three odd rows the alternating harmonics require only the polarizations, with the bounds in Corollary~\ref{signextra}.
\end{opmaintheorem}

At unit weights Theorems~\ref{full} and~\ref{generate} identify the four-graded character of the span in \eqref{span} with the product of Theta operators, at every symmetric-group label. The operator theorem for two commuting rows is due to Haiman \cite{Ha}. For two commuting rows and one odd row see \cite[Theorem F]{H}, and for one commuting row and two odd rows see \cite[Theorem 11.1]{V}. The superspace Vandermonde module of \cite[Theorem A]{EVW} realizes the single Delta character $\Delta^\prime_{e_{k-1}}e_n$. Here the two independent exterior degrees retain the action on every symmetric-group label. The step from one to two odd rows over the plane includes the entire family of ordinary row shapes with third part two.

The proof of Theorem~\ref{generate} can be read independently of the character calculation. Sections~\ref{eval} and~\ref{sing} give a determinant presentation. The complex in Section~\ref{sec:remaining} places the quotient inside a single local cohomology group. On a dense open part of its support we can write $y$ and $\phi$ as polynomials in $x$. Section~\ref{sec:curves} proves that this substitution retains every class, even after all moment equations have been imposed. The final step is a one-variable calculation with divided differences.

Theorem~\ref{boundary} gives the precise range of the proposed extension to several odd alphabets. Write $d$ for their total degree. As soon as three or more degrees are positive and $d<n$, one hook distinguishes the two characters. At $d=n$ and $r\ge3$ the same count gives a nonzero sign component. These calculations concern the defining quotient, so the obstruction is independent of any choice of a basis of harmonics.

We prove the result by inserting one distinguished label. A determinant on the labels can require an auxiliary label to occupy a site by itself. Deleting such a site contributes a second differential. It cancels the terms in the character calculation where a horizontal skew passes through the Theta operator. After imposing the equations at the distinguished label we obtain two consecutive exterior degrees of the desired quotient.

\begin{maintheorem}\label{theta}
For $m=n-p>0$ and every $f\ge0$,
\begin{equation}\label{desired}
 \Frob D_{n;p,f}
  =\Theta_{e_p}\big(\Frob (A_m)_f\big)
  =\Theta_{e_p}\Delta_{e_{m-f}}\big(e_m[Z/M]\big).
\end{equation}
In particular $D_{n;p,f}=0$ for $p+f>n$. Modulo $\sum_i\phi_i$ the answer is
\[
      \Theta_{e_p}\Delta'_{e_{m-1-f}}\big(e_m[Z/M]\big).
\]
We use zero for a negative elementary index.
\end{maintheorem}

For more exterior rows Theorem~\ref{allweights} classifies the independent coefficients of all moments that preserve dimensions with the ordinary list $c$ fixed. The decisive test for $5\le k<n$ occupies a single exterior multidegree. Merging two columns with different normalized coefficients would force a power of a coordinate to annihilate every cubic $z_i z_j(z_j-z_i)$ in a one-row complete intersection. Its socle degree rules this out.

Summing the input of Theorem~\ref{theta} in $f$ gives
$h_m[Z(1-\varepsilon u)/M]$, with $p_i[\varepsilon]=(-1)^i$ and weight $u$ on $\phi$. The theorem thus gives a module for the action of $\Theta_{e_p}$ on a rational symmetric function in every rank. At $f=0$ the input is $h_m[Z/M]$.

For comparison, D'Adderio, Iraci and Vanden Wyngaerd \cite[Conjecture 8.2]{DIVpre} proposed
\begin{equation}\label{coin}
     \Theta_{e_p}\Delta'_{e_{m-1-f}}e_m
      =\Theta_{e_p}\Theta_{e_f}\nabla e_{m-f}\qquad(f<m)
\end{equation}
after imposing also $\sum_i g(i)$ for every positive $g\in A$. The second expression uses \cite[Theorem 3.1]{DIV}. Thus the further quotient asks whether taking coinvariants on the input commutes with the construction \eqref{rel} on characters. Section~\ref{sec:remaining} proves that it does. The input coinvariant character was proved in \cite[Theorem D]{H}. We recover this specialization in the same recurrence. The combinatorial interpretation of \eqref{coin} is in \cite{Bai}. Theorem~\ref{omissions} gives the comparison after every horizontal skew.

\begin{maintheorem}\label{flat}
On $D_{n;p,f}$ the sequence
\[
       \sum_i x_i,\ldots,\sum_i x_i^m,\quad \sum_i y_i
\]
is regular whenever the module is nonzero. All higher pure $x$ power sums act by zero on its quotient. The same holds after dividing by $\sum_i\phi_i$. Thus these further relations multiply the respective formulas of Theorem~\ref{theta} by $(1-t)\prod_{i=1}^m(1-q^i)$.
\end{maintheorem}

The proof uses two symmetric groups. The $n$ labels are assigned to $m$ points, called sites. A coefficient of $\theta$ specifies $m$ omitted labels. Their images must list the sites once each. When an odd variable $\phi$ is used at a site hit only once, a pole occurs in the commuting matrix description. Removing these sites gives the filtration in Section~\ref{sing}. It serves both to prove that the evaluation is injective and to eliminate higher Ext.

\section{Evaluation on surjections}\label{eval}
Take a label set $S$ of size $n$ and sites $[m]$. Write $Y_i=(x_i,y_i,\phi_i)$ on the labels and use $P_b=(X_b,Y_b')$ and $\psi_b$ on the sites. For each map $\gamma:S\to[m]$ let $\gamma_*$ substitute $(P_{\gamma(i)},\psi_{\gamma(i)})$ at $i$. Put
\[
 d_T(\gamma)=\det(\one_{\gamma(i)=b})_{i\in T,\,1\le b\le m}
\]
for an ordered $m$-subset $T$. Write $[T]$ for the corresponding oriented generator. The volume pairing on $\C^S$ identifies $[T]$ with the complementary $\theta$ monomial, with the sign of the shuffle, after twisting by $\sgn_S$. Thus $D_{n;p,*}\otimes\sgn_S$ has presentation over $A_n$
\begin{equation}\label{basic}
 \sum_{i=0}^m(-1)^i g(u_i)[U\setminus u_i]=0,\qquad
 U=(u_0,\ldots,u_m),\quad g\in A .
\end{equation}
Indeed one multiplies a defining relation in \eqref{rel} by the exterior product on the complement of $U$. Move $g$ past the same number of exterior factors in each term. This contributes a common sign.

\begin{theorem}\label{inj}
The map
\[
       \sum_T F_T[T]\longmapsto
       \left(\sum_T d_T(\gamma)\gamma_*F_T\right)_{\gamma:S\twoheadrightarrow[m]}
\]
is injective on the presented module. In particular \eqref{basic} generates all relations among these determinants with coefficients in the marked superalgebra.
\end{theorem}
The relations vanish by expansion with a repeated column, since $g(u_i)$ on a fixed assignment is a linear combination of its indicator columns. We prove injectivity together with a description of the image.

\subsection{Commuting matrices}
Let $V=\C^m$ and let $\Comm_m$ denote the scheme of commuting endomorphisms $X,Y$ of $V$. Write
\[
 K(m,S,f)=
 \left(\C[\Comm_m\times V]\otimes V^{\otimes S}
               \otimes(\det V)^{-1}\otimes\bw^f V^*\right)^{\GL(V)}.
\]
Denote the auxiliary vector by $v$. A scalar matrix shows that the degree in $v$ is $n-m-f$. In negative degree the space is zero. For $m=0$ take $\C$ when $S$ is empty and $f=0$, and zero otherwise.

\begin{lemma}\label{fft}
The module $K(m,S,f)$ is presented by $F[T]\phi_J$ with $F$ an even-coordinate polynomial and $T\cap J=\varnothing$, $|J|=f$. Its relations are \eqref{basic} with $g$ an even-coordinate polynomial or such a polynomial times $\phi$, multiplied by exterior monomials on labels outside $U$ to reach degree $f$, and by arbitrary even-coordinate polynomials.
\end{lemma}
\begin{proof}
Use the alternating tensor in the positions $T$, the identity tensor of $\bw^f V$ in the positions $J$ with the dual factor retained, and copies of $v$ in the remaining positions. The variables at a position act by $X,Y$ on its output. This defines the indicated map into $K$. More explicitly, expand each exterior input as the unnormalized alternating sum in its ordered slots. Exchanging two slots of $T$ or of $J$ gives one minus sign in the corresponding tensor. In a diagonal basis, the coefficient at an ordered assignment is therefore $d_T(\gamma)$ times $\psi_{\gamma(j_1)}\cdots\psi_{\gamma(j_f)}$ when $v_b=1$. In \eqref{basic} with $g=h\phi$ we put this new odd input first, which avoids any position-dependent sign from sorting $J$.

Here are the details that no other relations are required. First polarize both matrices and distinguish the copies of $v$. A multilinear contraction joins the $m$ alternating inputs, the $f$ inputs of the other exterior factor and the vector inputs to the outputs by paths of matrix entries, with possible closed paths. This is the permutation description of tensor invariants by Schur--Weyl duality. In passing to commuting matrices one can interchange consecutive $X,Y$ on any path. These are all additional relations, since the ideal is generated by the entries of $XY-YX$ and taking covariants is exact. Indeed contract a tensor with one distinguished commutator in the same way. Hence a path carries a monomial and a closed path a trace.

For the dimension relations one only needs to interchange the $m$ determinant inputs with one further wire. To see this before depolarizing, let $b$ be the normalized antisymmetrizer on the $m$ inputs in the permutation algebra on all the wires. In the left ideal generated by $b$ the dimension kernel consists of the summands with more than $m$ rows. It is generated as a left ideal, allowing permutations of the remaining inputs on the right, by the antisymmetrizer on $m+1$ inputs containing the first $m$. For the direct verification let $a_U$ be an unnormalized antisymmetrizer on any $m+1$ wires. By Schur--Weyl duality the relations are spanned by left multiples of $a_U b$. If a determinant input $j$ is missing, use
\[
           a_{U\cup j} b=a_U\Big(1-\sum_{i\in U}(ij)\Big)b .
\]
For an input $i$ in the determinant, $(ij)b=-b$. For any other $i$ move $(ij)$ to the left, replacing $i$ by $j$ in the alternating set. The left side is itself a sum of left multiples of $a_{U'}b$ with $U'$ obtained by such a replacement, by coset expansion using one such $U'$. Division by $1+|U\cap[m]|$ and induction prove the assertion, numbering the determinant inputs first.

To pass from this calculation to the polarized tensors, right project on the other inputs by alternation on the $f$ wires and symmetrization on the vector wires. Polarization of the matrix variables uses simultaneous permutations of their input and output ends. The projections preserve the relation space. In the permutation description a relation containing the determinant is the original diagram minus the sum of its $m$ reconnections, by expanding the alternating sum into cosets of the first $m$ wires.

Cut the extra wire on its path. On a vector path the interchange moves its initial monomial to each possible position of the alternating tensor, giving \eqref{basic} with that monomial as $g$. On a path from the $f$ inputs it moves the corresponding odd factor too. These are the two stated relations after alternation and symmetrization of the inputs. On a closed path the interchange gives
\begin{equation}\label{loop}
            \trr h(X,Y)[T]=\sum_{i\in T}h(i)[T].
\end{equation}
On a path starting at the determinant, the term reconnecting the cut to its own input closes the initial segment into a trace. The other $m-1$ exchanges put this segment on the other determinant paths with the sign of a transposition. Together with the original term this is again \eqref{loop}. This eliminates all closed paths. Several loops may be removed in any order because the resulting multipliers commute. In particular, decorating a relation on the same diagram by an additional loop introduces no generator. The elimination respects \eqref{basic}, since on $U\setminus u_i$ the multiplier in \eqref{loop} is $\sum_{j\in U}h(j)-h(u_i)$, and both terms preserve the relations. All input symmetries are projections in characteristic zero.
\end{proof}

\section{Sites used once}\label{sing}
On the open set of distinct eigenvalues diagonalize the two matrices. Identify the covectors at the sites with the exterior symbols $\psi_b$. In the diagonal basis a coefficient with assignment $\gamma$ and exterior subset $J'$ of the sites acquires the vector factor
\begin{equation}\label{exps}
                \prod_{b=1}^m v_b^{|\gamma^{-1}(b)|-1-\one_{b\in J'}} .
\end{equation}
Indeed this follows by diagonal changes of basis, or by writing the determinant and the $f$ identity factors in Lemma~\ref{fft}. At $v_b=1$ the coefficients are precisely the evaluations in Theorem~\ref{inj}. These values determine a covariant. The commuting scheme is irreducible by \cite{MT} and is normal and Cohen--Macaulay by \cite[Theorem 1.2, over $\C$]{SY}, and the distinct diagonalizable locus is dense. In particular a coefficient with an occupied odd site can occur in $K$ only if that site is hit at least twice.

Filter the source in Theorem~\ref{inj} by allowing $|T\cap J|\le k$ on the monomials $[T]\phi_J$. For a $k$-set $I\subset S$, read off those assignments for which every label in $I$ forms a singleton fibre and all these sites occur in the exterior coefficient. Put these sites first, in the order of $I$, and remove their odd factors in that order. All other orderings are determined by the site sign. This map kills filtration degree $k-1$. Indeed, each of the specified labels must occur both in $T$ and in $J$. For a generator with $|T\cap J|=k$ this determines $I$ uniquely. Ordering $I$ differently changes both the determinant and the odd product by the same sign.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.92cm,y=.94cm,font=\small]
\definecolor{ink}{HTML}{285F7D}
\definecolor{rust}{HTML}{995023}
\foreach \i/\b in {1/1,2/2,3/2,4/3,5/4,6/4,7/4}{
  \node (m\i) at (\i*1.45,1.55) {$\i$};
}
\foreach \b/\u in {1/1.45,2/3.625,3/5.8,4/8.7}{
  \node[draw=ink,fill=ink!4,minimum width=1.12cm,minimum height=.54cm] (s\b) at (\u,0) {$P_{\b}$};
}
\foreach \i/\b in {1/1,2/2,3/2,4/3,5/4,6/4,7/4}{
 \draw[ink,->] (m\i)--(s\b);
}
\foreach \i in {1,3,4,7}{\node[ink] at ($(m\i)+(0,.47)$) {$[T]$};}
\foreach \i in {1,2,6}{\node[rust] at ($(m\i)+(.45,0)$) {$\phi$};}
\foreach \b/\d in {1/{-1},2/0,3/0,4/1}{\node at ($(s\b)+(0,-.63)$) {$\d$};}
\node[anchor=east] at (.25,-.63) {exponent};
\end{tikzpicture}
\caption{The exponents of $v_b$ in \eqref{exps}. Only label $1$ contributes a pole. At site $2$ the odd factor and the determinant use different labels.}
\end{figure}

It follows that the $k$th quotient is
\begin{equation}\label{fil}
  \bigoplus_{\substack{I\subset S\\ |I|=k}}
    \C[x_i,y_i:i\in I]\otimes K(m-k,S\setminus I,f-k).
\end{equation}
In detail, in each summand adjoin $I$ to the determinant and multiply by $\phi_I$. The relations in Lemma~\ref{fft} lift by adjoining $I$ to $U$ and multiplying by $\phi_I$. Choosing a term indexed in $I$ either lowers the filtration degree or gives zero by a repeated odd factor. Thus the displayed sum surjects onto the quotient. Restriction to the singleton fibres recovers each summand separately, by the diagonal calculation. Thus the restriction composed with the indicated surjection is the diagonal embedding of the summands. This proves \eqref{fil}. A kernel element of filtration degree $k$ has zero restriction, so it belongs to degree $k-1$. Descent proves Theorem~\ref{inj}. If all sites are removed, the only possible residual summand has no labels and no odd factors. In particular $p+f\le n$ when the module is nonzero.

\section{The equivariant Ext groups}\label{secext}
Let $R=\C[P_1,\ldots,P_m]$, $G=\bS_m$ and $H_m=\Hilb^m(\C^2)$. Write $B$ for the tautological algebra, $L=\det B$ and $P$ for the Procesi bundle. Set
\[
       G_f=\Gamma(H_m,P\otimes\bw^f B),\qquad
       N(m,S)=\Gamma(H_m,P^*\otimes B^{\otimes S}).
\]
On ordered distinct sites use the idempotent basis of $B$. The submodule $\NN(m,S)$ of $N(m,S)$ consists of tensors supported on surjections. We use the conventions and pair test of \cite[\S2, Lemma 2.2(a)]{H}, the filtration and vanishing of \cite[Theorem 3.1]{H} and determinant generation in \cite[Theorem 3.7]{H}. In particular the two bundles above are acyclic, $G_f$ is generated over $R$ by the wedges of monomials, and $\NN$ is generated by $d_T$ under multiplication by site and marked coordinates. For $G_f$ this is Haiman's polygraph theorem \cite{Ha}. The marked coordinates on a component $\gamma$ are $P_{\gamma(i)}$.

\begin{theorem}\label{ext}
As spaces with the action on $S$,
\[
 \Ext^i_{R\rtimes G}\big(G_f,\sgn_G\otimes\NN(m,S)\big)=
 \begin{cases}
      \sgn_S\otimes D_{n;p,f},&i=0,\\
      0,&i>0 .
 \end{cases}
\]
Here internal degrees of maps are retained.
\end{theorem}

\subsection{The Hom space}
A homomorphism on distinct sites is a family of exterior coefficients as above. Pair a wedge of $f$ monomials with the $f$ evaluations, using the determinant. Because the wedges span when the sites are distinct, this describes all maps there. The coefficients are polynomials since the diagonals in the ordered plane have codimension two. The target is torsion free, so restriction is injective.

For a pair of sites $b,c$, expand the marked tensors using the sum and difference of the two idempotents and the other idempotents. Expand the exterior factors in the same way using the evaluations. Write $h$ for the number of marked differences and $r$ for the number of exterior differences, either zero or one. Then the coefficient must belong to
\begin{equation}\label{pair}
                   (X_b-X_c,Y_b'-Y_c')^{\max(h-1-r,0)} .
\end{equation}
Indeed $N(m,S)$ requires order $h-1$ when positive. A difference of evaluations on a monomial gives one order. For necessity localize at the generic point of the pair diagonal. Interpolation separates the other points, and on this pair the polynomial evaluations span the sum and every multiple of the difference by the pair ideal. Testing a wedge with one such multiple gives the stated order. Powers of the pair ideal are primary, so the tests suffice globally. More precisely, testing against all multiples from the pair ideal $I$ gives the colon $(I^{h-1}:I)=I^{h-2}$ for $h\ge2$. The variables cutting out the pair are independent, and at most one difference direction can occur in a wedge. Every element of Theorem~\ref{inj} gives a map: on a generator the exterior pairing just multiplies $d_T$ by a polynomial in the marks.

Conversely filter such maps by the largest number $k$ of singleton fibres carrying odd factors in a nonzero coefficient. At $k=0$ the space is precisely $K(m,S,f)$. To verify this, take a cyclic vector $v$ for $X,Y$. On the cyclic locus the family gives a section of
\[
                   B^{\otimes S}\otimes L^{-1}\otimes\bw^f B^* .
\]
The sign on the ordered sites is absorbed by the determinant. On the two-point blowup let $s$ cut out the exceptional divisor. The lattice of $B$ has the sum and $s$ times the difference as basis on the pair, while $B^*$ has the dual sum and $s^{-1}$ times the dual difference, up to units. The determinant changes the order by $-1$. Thus a coefficient with $h,r$ has required order $h-1-r$. The extension test here is \eqref{pair}: on the isospectral Hilbert scheme a marked difference costs one copy of the exceptional divisor, while the inverse determinant and each dual difference allow one pole each. This follows from the two-point calculation of \cite[Section 2.2]{H}, since the complement of these charts has codimension at least two. Descent uses $P^G=\OO$. In terms of the cyclic basis $h\mapsto h(X,Y)v$, this is an equivariant function on cyclic triples.

The only divisors left to test on $\Comm_m\times V$ have general point a distinct diagonal pair with one $v_b=0$. Indeed the locus where neither matrix admits a cyclic vector has codimension at least two \cite[Lemma 2.6.4]{Gin}. Elsewhere noncyclic vectors for the pair lie in finitely many hyperplanes for a cyclic matrix, so over any proper closed subset of the base they contribute no divisor. Formula \eqref{exps} gives regularity on the remaining divisors, and normality gives the assertion.

For $k>0$ take the same singleton restrictions as in \eqref{fil}. On the other sites the coefficients satisfy \eqref{pair} and have no further occupied singleton. They therefore lie in the corresponding $K$, with polynomial coefficients on the removed sites. All such coefficients lift by \eqref{fil}. Subtract and descend in $k$. This proves the degree-zero assertion.

\subsection{Vanishing}
Let $D^\bullet$ be the derived Hom in Theorem~\ref{ext}, and $\mathfrak d$ the ideal of the small diagonal on the symmetric power. For local cohomology it suffices to use its radical on any of the finite covers. We first show
\begin{equation}\label{loc}
 H^j_{\mathfrak d}(D^\bullet)=H^j_{\mathfrak d}(H^0D^\bullet)=0
       \quad(j<m-1),\qquad
 H^{m-1}_{\mathfrak d}(H^0D^\bullet)\hookrightarrow
             H^{m-1}_{\mathfrak d}(D^\bullet).
\end{equation}
For the first vanishing use a finite equivariant free resolution of $G_f$ in nonpositive degrees. The Hom terms are summands of sums of $\NN(m,S)$, which has depth at least $m-1$ along the small diagonal by \cite[Lemma 3.3]{H}.

For $K(m,S,f)$ use the commuting scheme. The locus of pairs with a single joint eigenvalue has dimension $2+m^2-1$, since the commuting nilpotent variety is irreducible of dimension $m^2-1$ \cite{Bar}. Thus it has codimension $m-1$. Cohen--Macaulayness gives the required depth before taking covariants, and taking invariants commutes with the invariant \v Cech complex. In \eqref{fil} the summands with $0<k<m$ have depth at least $m-k-1+2k$, since the $k$ free points must equal that eigenvalue. For $k=m$ the bound is $2m-2$. Thus for $m\ge2$ it suffices to prove injectivity in \eqref{loc} on $K(m,S,f)$. Indeed the quotient by $K$ has depth at least $m$, so its local cohomology does not contribute through degree $m-1$.

Use as the first free module $R\otimes E$ with a finite set of wedge generators for $G_f$ as basis of $E$, retaining their internal shifts. These generators are invariant on the ordered sites. Hence the first equivariant Hom term is
\[
 E^*\otimes(\sgn_G\otimes\NN)^G
        =E^*\otimes K(m,S,0).
\]
Here we use only the Hom calculation above for $f=0$. Then $G_0=R$ and there are no occupied singletons. In particular both sides of the next local cohomology test are covariants on the \emph{same} affine scheme. The map to the first Hom term evaluates the covariants on wedges of vectors $h(X,Y)v$. On the cyclic locus these vectors span $V$, so the map of bundles is locally split injective. The monomials may be taken to include all of degree below $m$, by the increasing filtration of a cyclic algebra. The local cohomology sheaves along the single-eigenvalue locus vanish below $m-1$ there. Consequently in degree $m-1$ local cohomology on the cyclic open is the space of global sections of the first possibly nonzero local cohomology sheaf. A locally split injection induces an injection on this sheaf and therefore on those sections. Restriction to the cyclic locus is injective in that degree on the source: its closed complement meets the single-eigenvalue locus in codimension at least $m$, since the latter is irreducible and contains cyclic triples. Take invariants after this test. On the affine scheme the pullbacks of invariant equations of $\mathfrak d$ cut out the support just used, and the corresponding \v Cech complexes commute with taking covariants. Hence the composite into the local cohomology of the first Hom term is injective. The chain maps from zeroth cohomology to the Hom complex and from this nonnegative complex to its first term compose to the inclusion just tested. This proves the injection in \eqref{loc}.

We argue by induction on $m$, the assertion for $m=1$ being immediate. Off the small diagonal the positive Ext groups vanish. Indeed one can separate two nonempty groups of sites after an \'etale base change on the symmetric power, replacing the group by the product of the two symmetric groups. The idempotents split, $G_f$ decomposes by the exterior degrees in the two groups, and $\NN$ decomposes according to the inverse images of the groups in $S$, with a surjection in each. This follows directly from the pair conditions, since the ideals of cross pairs become unit ideals. The assertion follows by the tensor product of resolutions. The cone of $H^0D^\bullet\to D^\bullet$ therefore has cohomology supported on the small diagonal. Its local cohomology is itself. By \eqref{loc} it vanishes in degrees below $m-1$.

To eliminate the remaining degrees use the equivalence
\[
       \Phi(F)=\RG(H_m,P^*\otimes F),\qquad
       \bW=\Phi^{-1}(\NN(m,S))\otimes L^{-1}.
\]
Here we use the Bridgeland--King--Reid equivalence in the form of \cite[Section 5]{Ha}, with $P^*=P\otimes L^{-1}\otimes\sgn_G$. Thus
\[
   \Phi(L\otimes\bw^f B)=\sgn_G\otimes G_f,\qquad
   D^\bullet=\RG(H_m,\bW\otimes\bw^f B^*).
\]
The inverse sends a free equivariant module to a summand of a sum of copies of $P$. In particular $\bW$ is in nonpositive degrees.

We claim that there is a map from a finite sum of shifted copies of $P$ to $\bW$ surjective on zeroth cohomology sheaves, where the shifts are internal. Indeed $\Phi(L\otimes P)$ is the ring of the union of permutation graphs, twisted by sign on the sites. This is the bijection case of $\NN$ by \cite[Remark 3.6 and Theorem 3.7]{H}. For a chosen $T$ send its determinant generator to $d_T$ times any marked monomial, acting on the other slots by the unit. The graph relations hold on its support. In fact the map on a polynomial in the ordered sites and the sites assigned to $T$ is substitution on the graph of $\gamma|_T$, times $d_T(\gamma)$ and the chosen monomial, and is zero elsewhere. The intersection of the graph ideals kills this map. The sign on the source is precisely the transformation of $d_T$. These maps together surject by determinant generation. Finitely many suffice over $R$. The inverse image of the kernel is nonpositive, which proves the claim after the inverse determinant twist.

Now $P\otimes\bw^f B^*=\sgn_G\otimes P^*\otimes\bw^{m-f}B$ is acyclic by \cite[Theorem A]{H} for $0\le f\le m$. The cone of the claimed map is in degrees at most $-1$, and the Hilbert--Chow fibres have dimension at most $m-1$. Hence $H^iD^\bullet=0$ for $i\ge m-1$ when $m\ge2$. This proves Theorem~\ref{ext}.

\section{The Theta operator}\label{sectheta}
For $\rho\vdash m$ write $B_\rho$ for the sum of its cell weights $q^it^j$ starting at zero, $B_\rho^*$ for the sum of their reciprocals and $T_\rho$ for the product. Normalize by
\[
     e_m[UZ/M]=\sum_{\rho\vdash m}
              \Ht_\rho[U]\Ht_\rho[Z]/w_\rho .
\]
We use the conventions of \cite{DIV}. Thus $\Delta_g,\Delta'_g,\nabla$ have eigenvalues $g[B_\rho],g[B_\rho-1],T_\rho$ respectively, and on positive input $\Theta_g$ is multiplication by $g[Z/M]$ conjugated by the diagonal operator with eigenvalues $\prod_{\beta\in B_\rho,\,\beta\ne1}(1-\beta)$.

Write $A_\rho[Z]$ for the derived fibre character of $\Phi^{-1}(\NN(m,S))$ at the fixed point $\rho$, taking the sign twist on the labels $S$. The localization formula for $P^*$ gives
\begin{equation}\label{loc1}
 \omega_U\Frob_{G,S}(\NN(m,S)\otimes\sgn_S)
       =\sum_{\rho\vdash m}\frac{\Ht_\rho[U]}{w_\rho}A_\rho[Z].
\end{equation}
Use the restriction complex of \cite[Remark 3.5]{H}. In degree $j$ it deletes $j$ sites with the sign of the deleted set, using all assignments on the remaining sites and retaining the polynomial ring of the deleted sites. Consequently the left side of \eqref{loc1} is
\[
 \sum_{j=0}^m(-1)^j h_j[U/M]
       \sum_{\sigma\vdash m-j}\frac{\Ht_\sigma[U]}{w_\sigma}e_n[ZB_\sigma].
\]
The sign of deletion becomes the complete function under $\omega_U$. More explicitly, the polynomial ring of $j$ deleted points has character $h_j[U/M]$ before the deletion sign. In the other group the fibre of $P^*$ has character $\omega\Ht_\sigma/T_\sigma$. Multiplication by $T_\sigma/w_\sigma$ and application of $\omega$ give the displayed normalization. The elementary function of degree $n$ is the sign-twisted tensor power on the marks.

Let $\bK_n$ send $\Ht_\sigma[Z]$ to $e_n[ZB_\sigma]$ in all degrees, including the empty diagram. Under the scalar product with norms $w_\rho$ on this orthogonal basis, multiplication by $h_j[U/M]$ has adjoint $e_j^\perp$ in the usual Hall notation. This follows on power sums from the Cauchy identity above. Hence
\[
       A_\rho=\bK_n\left(\sum_j(-1)^j e_j^\perp\Ht_\rho\right)
               =\bK_n\big(\Ht_\rho[Z-1]\big).
\]
By Theorem~\ref{ext} and localization on $H_m$ the answer is therefore
\[
       \Frob D_{n;p,f}=
          \sum_{\rho\vdash m}\frac{e_f[B_\rho^*]}{w_\rho}
               \bK_n\big(\Ht_\rho[Z-1]\big).
\]
Indeed the inverse tangent factor $T_\rho/w_\rho$ cancels the inverse determinant. 

The deleted sites act by plethystic translation. To undo it we use two horizontal skew identities. With $\Theta_{e_0}=1$ and positive Theta operators zero on constants, D'Adderio and Romero \cite[Theorems 3.2 and 4.2]{DR} give
\begin{equation}\label{DRskew}
 \bK_n|_{\Lambda_d}=h_d^\perp\Theta_{e_n},\qquad
 h_i^\perp\Theta_{e_n}=\sum_{b=0}^i
              \Theta_{e_{n-b}}\Delta_{e_b}h_{i-b}^\perp.
\end{equation}
In the first formula $n>0$ and $\Lambda_d$ denotes label degree $d$. Thus for any homogeneous $F$ of degree $m\le n$,
\begin{align*}
 \bK_n(F[Z-1])
 &=\sum_{j=0}^m(-1)^j h_{m-j}^\perp\Theta_{e_n} e_j^\perp F\\
 &=\sum_{b=0}^m\Theta_{e_{n-b}}\Delta_{e_b}
       \sum_{j=0}^{m-b}(-1)^j h_{m-b-j}^\perp e_j^\perp F
   =\Theta_{e_{n-m}}\nabla F .
\end{align*}
The inner sum is the adjoint of the coefficient of degree $m-b$ in the product of the complete and signed elementary series. Only $b=m$ remains. This proves the unskewed operator identity on all of $\Lambda_m$, including $n=m$. At $F=\Ht_\rho$ it gives
$\bK_n(\Ht_\rho[Z-1])=T_\rho\Theta_{e_p}\Ht_\rho$. Complement the $f$ cells to obtain \eqref{desired}, using $\Ht_\rho[1]=1$. The case $p=0$ identifies the input as $(A_m)_f$.

Finally $\sum_i\partial_{\phi_i}$ preserves the ideal in \eqref{rel} and contracts $\sum_i\phi_i$ to $n$. Its kernel splits off that exterior generator, so the series in $u$ is divided by $1+u$ in the quotient. This removes the unit cell from the reciprocal alphabet and gives the primed operator of Theorem~\ref{theta}.

\section{The sheaf on the Hilbert scheme}\label{secsheaf}

The localization calculation used a derived fibre. The object itself admits a description inside a tensor power. Put $T=\Phi^{-1}\NN(m,S)$, so $\bW=T\otimes L^{-1}$. Write $B'=B/\OO$, identified by trace with the complement of the unit, and let $Z_m$ be the punctual fibre at zero.

\begin{maintheorem}\label{tsheaf}
The object $T$ is a reflexive sheaf. It is the subsheaf of $B^{\otimes S}$ generated, as an ideal in this algebra, by the images of $L=\bw^m B$ in all $m$-subsets of the slots. It has a resolution of length at most $m-1$ by summands of sums of the Procesi bundle. For every pair of partitions $\alpha,\beta$ set $Q=\Schur_\alpha B\otimes\Schur_\beta B'$. Then
\begin{align*}
 H^i(H_m,\bW\otimes Q)&=0 &&(i>0),\\
 H^i_{Z_m}(H_m,T\otimes Q^*)&=0 &&(i<m+1).
\end{align*}
The Frobenius series of $\sgn_S\otimes\Gamma(H_m,\bW\otimes Q)$ is
\[
       \Theta_{e_p}\nabla\Delta_{s_\alpha}\Delta'_{s_\beta}
                        \big(e_m[Z/M]\big).
\]
In particular all these rational functions have Schur-positive expansions in the label alphabet, degree by degree. This includes arbitrary further nonnegative powers of $\nabla$ by taking determinant twists.
\end{maintheorem}

\begin{proof}
Both $N(d,S)$ and $\NN(d,S)$ have projective dimension at most $d-1$ over the polynomial ring of the $d$ ordered points for $d>0$. Indeed \cite[Lemma 3.3]{H} gives depth at least $d-1$ along the small diagonal. Translation splits off the two coordinates of the first point, by the pair conditions and the definition of surjection. Thus the depth at the homogeneous maximal ideal is at least $d+1$. Use Auslander--Buchsbaum there and a minimal graded resolution, choosing equivariant lifts by averaging. At $d=1$ this is immediate. Induction from a subgroup after adding free points preserves this bound.

Use such a resolution to represent $T$ in degrees $1-m,\ldots,0$ by summands of sums of $P$. Off the inverse image $E$ of the small diagonal it is a sheaf by induction. Indeed on the open sets separating two nonempty groups of points, the Procesi kernel is induced from the two smaller kernels \cite[Section 2.1]{H}, and the module splits as in the proof of Theorem~\ref{ext}. The inverse transform therefore gives exterior products of the smaller objects. One may check this on the projective resolutions after ordering the two groups. The initial case is the plane. For $m\ge2$ the codimension of $E$ is $m-1$ by the dimension of the punctual Hilbert scheme \cite{Bri}. Local cohomology sheaves with support in $E$ of the displayed complex vanish in negative degrees, since the terms are locally free on a smooth variety. The localization triangle now gives the assertion in all degrees below zero.

To see that $T\to B^{\otimes S}$ is injective, use the restriction complex from \eqref{loc1}. Its term of index $j>0$ after inverse transform is represented in degrees at least $1-(m-j)$ before placing it in index $j$, by the projective dimension bound just proved. The term for $j=m$ is zero as $S$ is nonempty. Consequently the local cohomology sheaves along $E$ of these terms, including their positions, start in degree at least $2j$. The term at zero is the bundle $B^{\otimes S}$. Thus $T$ has no local sections supported on $E$. The map is injective off $E$ by the same product argument, and therefore injective everywhere.

The determinant maps $L\to B^{\otimes S}$ factor through $T$. Under $\Phi$ their sources are the polynomial ring of ordered sites twisted by sign, and their maps on the distinct locus are $d_J$ for the chosen subsets $J$. The images have surjective support. Multiplication in each marked slot preserves that condition and hence preserves $T$. To see generation use the maps from $L\otimes P$ in the proof of Theorem~\ref{ext}. Their composites into $B^{\otimes S}$ on distinct points assign the ordered sites bijectively to $J$, multiply by the determinant sign and then by a marked monomial. The evaluation $P\to B^{\otimes J}$ implicit here need not extend separately. Instead use the surjection $B^{\otimes J}\to P$ given by evaluating the $m$ entries in their order on the isospectral scheme. It is onto since the ordered coordinates generate its algebra over $H_m$. Precomposing the map from $L\otimes P$ gives multiplication of the alternating tensor by the entries in $J$ and by the marked monomial. This equality on distinct points holds everywhere in the bundle. The surjection from the sum of these maps proves the ideal description.

Reflexivity follows from Proposition~\ref{reflex} below, which uses only the sheaf assertion and the projective dimension estimate. Tensor the resolution of $T$ by $L^{-1}\otimes Q$. All terms are acyclic by \cite[Theorem A]{H} and Schur--Weyl duality, giving the first vanishing. The localization argument of the preceding section now inserts $s_\alpha[B_\rho]s_\beta[B_\rho-1]$ in place of $e_f[B_\rho^*]$. This proves the character formula.

For the second vanishing, $\Phi(Q)$ is concentrated in degree zero by the same theorem. Hence
\[
 \RHom_{H_m}(T,Q)=
 \RHom_{R\rtimes G}(\NN(m,S),\Phi(Q))
\]
has degrees at most $m-1$. For clarity, project $H_m$ properly to the symmetric power. Both have trivial canonical sheaf and dimension $2m$, the latter being a finite special linear quotient. Grothendieck duality identifies the dual of the derived pushforward of $T\otimes Q^*$ with the pushforward of $\RHom(T,Q)$, with no relative shift. Local duality at the origin therefore gives vanishing below $2m-(m-1)$ as claimed.
\end{proof}

\begin{proposition}\label{reflex}
The ideal $T$ is reflexive. Its local projective dimension is at most $\max(0,m-3)$, so it is a bundle for $m\le3$. Moreover the inverse transform of the restriction complex is an exact sequence of coherent sheaves starting with $T\hookrightarrow B^{\otimes S}$.
\end{proposition}
\begin{proof}
At index $j>0$ put $d=m-j>0$. The term is induced from $N(d,S)$ tensored with the polynomial ring on $j$ deleted sites and their sign. Its inverse transform has a locally free representative starting in degree $1-d$. In the total object this starts in degree $1-m+2j$. The term of index zero is a bundle. Taking the successive cones thus proves the local projective dimension bound. Equivalently, tensor the filtered object with any residue field and use the same lower bounds on degrees. At a point over the small diagonal of codimension $c\ge m-1$ the depth is at least $c-\max(0,m-3)$. Away from it use the product decomposition and induction. Exterior products of reflexive sheaves here are reflexive, as duals commute with exterior products by finite presentations and flat base change over the field. The depth criterion for reflexivity proves the first assertion.

We check that the individual terms after inverse transform are sheaves. Write $X_i$ for the isospectral Hilbert scheme of $i$ points. Before taking invariants under $\Sn_d\times\Sn_j$ the inverse transform in question is the derived pushforward to $H_m$ from
\[
                      X_m\times_{(\C^2)^d}X_d
\]
of the pullback from $H_d$ of $B_d^{\otimes S}\otimes L_d^{-1}$, with the two sign twists on $d$ and $j$. Indeed the inverse functor tensors over the ordered coordinate ring with $P_m$ and takes invariants. Substitute $N(d,S)=\RG(H_d,P_d^*\otimes B_d^{\otimes S})$ and use $P_i=(X_i\to H_i)_*\OO$ and the duality for $P_d$. This gives the displayed product initially as a derived fibre product.

The $2d$ equations identifying the first $d$ points form a regular sequence. Both factors are Cohen--Macaulay by finite flatness over the smooth Hilbert schemes. If the ordered $m$ points have $v$ distinct values and the first $d$ have $u$, the dimension on that stratum is at most
\[
            2v+(m-v)+(d-u)\le 2m,
\]
by the punctual dimension bound and $v-u\le j$. This is the expected dimension bound, so the equations are regular locally along the product. The ordinary pushforward in the derived category therefore has no negative cohomology. The free resolution already gives no positive cohomology. Taking invariants preserves both assertions. Now the spectral sequence of the restriction complex has a single row and its total object is $T$ in degree zero.
\end{proof}

\section{Pure power sums}
\begin{proof}[Proof of Theorem~\ref{flat}]
The filtration \eqref{fil} is preserved by every label coordinate in the plane. In its $k$th quotient the $k$ singled out points are free, and the other coordinates act on the covariants by the corresponding matrix in the specified tensor position. The module is finite over the ring of symmetric polynomials in the $m$ sites. Indeed the evaluation embeds it into a finite sum of copies of $R$ with exterior factors, and each site sum acts by multiplication by the sum over $T$ on $[T]$. This last assertion follows on every nonzero component of $d_T$.

On each quotient take the commutative algebra of operators generated by the site invariants and the marked plane coordinates. The support is contained in the union of the graphs of surjections to the $m$ sites, viewed over their symmetric power. This follows by taking the singleton evaluations in \eqref{fil}. The radical on the support of the first $m$ marked $x$ power sums is the radical of setting all site $X$ coordinates to zero. Indeed if $c_1,\ldots,c_l$ are the distinct nonzero values with positive multiplicities $b_i$ among the labels, the equations $\sum b_i c_i^j=0$ for $1\le j\le l$ contradict invertibility of the Vandermonde matrix times the diagonal of the $c_i$. Every site is used.

For the commuting scheme of size $d=m-k$, setting all eigenvalues of $X$ to zero has codimension $d$. For each nilpotent Jordan type with centralizer dimension $c$, the orbit has dimension $d^2-c$ and the commuting matrix $Y$ has $c$ parameters. There are finitely many such types. Including the free points raises the codimension by $k$. By \cite{SY} the ambient scheme is Cohen--Macaulay, so local cohomology with this support vanishes below $m$. The equations can be taken to be the coefficients of the characteristic polynomial of $X$ together with the free points' first coordinates. They are invariant. Taking covariants therefore preserves the vanishing, as does replacing the ideal by any ideal with the same radical on the support. This proves the vanishing for the $m$ marked power sums on each quotient and hence on the entire module. The grade criterion for a regular sequence applies, using the positive grading at the homogeneous maximal ideal.

The characteristic polynomial of the $m$ site coordinates annihilates each marked $x_i$, as one sees on surjections. Its coefficients act by the site invariants above. Thus the marked power sums satisfy the same recurrence from order $m$ onwards, and all orders above $m$ vanish in the quotient. Translation in $y$ preserves \eqref{rel} and the $x$ equations. The change to the mean and the centred variables splits off the mean as a polynomial variable. This gives the last regular element. The splitting by odd contraction commutes with these power sums, so the same conclusions hold modulo $\sum_i\phi_i$.
\end{proof}

\subsection{Weighted equations of arbitrary degree}

The regularity extends to complete intersections of plane curves and independent label weights. The following criterion is useful because it involves ordinary configurations of distinct points. Let $F_1,\ldots,F_b$ be homogeneous positive-degree polynomials in the $n$ marked points. For every ordered partition of the labels into $s$ nonempty groups, $1\le s\le m$, substitute a common point in each group. On the locus where the $s$ points are pairwise distinct let $d_s$ denote the dimension of their common zero set, taking the maximum over the partitions and putting $\dim\varnothing=-\infty$.

\begin{theorem}\label{slice}
If $d_s\le m+s-b$ for every $s$, then $F_1,\ldots,F_b$ is a regular sequence on each nonzero $D_{n;p,f}$ and on its nonzero quotient by the odd sum. In particular let $h,g$ be positive-degree binary forms with no common projective zero. For two independent lists of complex weights $a_i,c_i$, each with all nonempty subset sums nonzero, the following $m+1$ operators act freely as polynomial variables:
\[
    \sum_i a_i h(P_i)^j\quad(1\le j\le m),\qquad
    \sum_i c_i g(P_i).
\]
Here $P_i$ denotes the marked point at label $i$. Every higher weighted sum of powers of $h$ acts by zero after quotienting. The same freeness holds for inhomogeneous $h,g$ whose top forms meet the indicated condition.
\end{theorem}
\begin{proof}
Consider a summand of \eqref{fil} with $k$ free points and matrix size $d=m-k$. The support statement in the proof of Theorem~\ref{flat} gives the indicated substitutions for the marked coordinates. Suppose the matrix pair has $l$ distinct joint eigenvalues with multiplicities $d_i$. For fixed eigenvalues the space of such pairs has dimension
\[
       d^2-\sum_i d_i^2+\sum_i(d_i^2-1)=d^2-l
\]
by simultaneous primary decomposition and \cite{Bar}. If there are $s$ distinct points in all, $s\le l+k$. Before taking covariants the constrained locus has dimension at most $d^2-l+d_s$, omitting the unrestricted auxiliary vector. Indeed one can project to the symmetric functions of the eigenvalues and the free points. The image is contained in the finite union obtained from the partitions above, assigning every eigenvalue and free point to its corresponding group. Its inverse image therefore has codimension at least
\[
               d+2k+l-d_s \ \ge\ b.
\]
This also handles $d=0$. The locus just used may be taken closed by using the images of the closed ordered configuration equations under the finite quotient, including collisions. Cohen--Macaulayness before taking covariants and the invariant \v Cech argument of the proof of Theorem~\ref{flat} give grade at least $b$ for the marked ideal. More explicitly the ideal of that closed locus on the base is contained in the radical of the marked ideal on the support. Vanishing for the former implies vanishing for the latter by iterating local cohomology. Pass through the filtration and the odd splitting to obtain regularity.

For the stated sequence Vandermonde inversion forces all $s$ points onto $h=0$. Each component of the product of these curves is a product of lines, and the final equation restricts to a nonzero polynomial there. Indeed the coefficient on each group is nonzero and $g$ is nonzero on its line. Thus $d_s\le s-1$. Homogeneous lifts of a vector space basis modulo a positive graded regular sequence freely generate over its polynomial algebra, by graded induction and the Hilbert series. The characteristic polynomial recurrence of the proof of Theorem~\ref{flat} applies to $h$ as well. For lower-order perturbations the leading forms freely generate in the associated graded, and taking leading terms proves the same assertion by induction on degree.
\end{proof}

\section{The remaining moments}\label{sec:remaining}

We work with the determinant presentation of Theorem~\ref{inj}. Set $S=[n]$, $C=S\sqcup\{*\}$ and $N=n+1$. Write $D(d,U)$ for that presentation with $d$ sites and labels $U$, including all $\phi$-degrees. Thus it carries the sign twist on $U$. Use the variable $u$ for the $\phi$-degree. In coefficient algebras and tensor products we use the usual signs for odd variables. In particular $\bw^k A$ is the alternating summand of the signed tensor power.

\subsection{The complex}
Fix $1\le m\le N$. The terms below have $m$ sites in total. Of these, $k$ are set aside and $d=m-k$ are active. The active sites receive the labels in $C$ and an ordered list of $j$ auxiliary labels. Put
\[
 V_{j,k}=\Alt_j D(d,C\sqcup[j])\otimes\bw^k A,\qquad
     0\le k<m .
\]
Here $[j]$ is disjoint from $C$, and $\Alt_j$ means the sign subspace for the auxiliary permutations in the determinant presentation. On assignments we have alternating functions of $j$ site arguments, with the other labels fixed. They vanish if two of these arguments coincide. We extend every coefficient by zero on nonsurjections. The exterior factor records the sites set aside.

For a core label $a\in C$ write $\iota_a$ for evaluation of the first auxiliary argument at the site of $a$. The result belongs to $V_{j-1,k}$. Indeed replace the auxiliary label in its polynomial and in its determinant, taking zero for a repetition. Insertion of a unit is the alternating sum $e\wedge$ which ignores each possible argument in turn, starting with sign $+$. It satisfies
\[
          \iota_* (e\wedge)+(e\wedge)\iota_*=1 .
\]
These formulas are on alternating functions, with evaluation in the first argument and no factor $j$.

The other operation $\delta:V_{j,k}\to V_{j-1,k+1}$ restricts to assignments on which the first auxiliary label is alone at a site. Put this site last in the active ordering, take the resulting coefficient and put its function first in the exterior factor by exterior multiplication. This is well defined since the auxiliary label must belong to the determinant on such an assignment. Move it to the last position in the determinant with the reordering sign and delete it. If $d=1$ set $\delta=0$, as the core is nonempty. Two successive restrictions before exterior multiplication are symmetric in the two deleted sites. Interchanging them changes both the determinant sign and the sign of the auxiliary arguments. Thus $\delta^2=0$. Also
\[
 \delta\iota_a+\iota_a\delta=0,\qquad
 \delta(e\wedge)+(e\wedge)\delta=0 .
\]
For the first identity the argument evaluated at a core label cannot occupy the singleton site. For the second, a term ignoring the singleton gives zero since the remaining labels do not cover that site. The other terms in each identity pair by the alternating signs.

Write $c=\sum_{i\in S}c_i$ in the next display only, and put
\[
      \partial=\sum_{i\in S} c_i\iota_i-c\iota_* .
\]
Take $\ker\iota_*$ and divide by $\phi_*$. Denote the resulting summands by $U_{j,k}$. Both operations split. For the odd quotient use simultaneous odd translation on the active sites, whose derivative contracts $\phi_*$ to $1$. Equivalently in the determinant presentation use $\phi_i-\phi_*$ at the other labels. Translation preserves the relations, commutes with evaluation and leaves every determinant unchanged. The quotient map commutes with deletion since the distinguished label stays active. When a splitting of this map must also commute with deletion, translate all sites, including the free ones, at the same time. We have $U_{j,k}=0$ for $j\ge d$, since an alternating function of $d$ sites in the kernel must vanish. The operators $\delta,\partial$ descend and anticommute, and $\partial^2=0$ by alternation. For a homogeneous factor moved through other factors we use the tensor sign. For instance the map $A\otimes A\to\bw^2 A$ kills $u\otimes v+(-1)^{|u||v|}v\otimes u$. This is the symmetry of the two deleted factors, including when both are odd.

Place $U_{j,k}$ in degree $-j$ with differential $\partial+\delta$. Tensor this complex with the Koszul complex on $x_*,y_*$, with its generators in degree $-1$ and weights $q,t$. Call the total complex $K_m$. Its lowest possible degree is $-m-1$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.72cm,y=1.03cm,font=\small,>=Latex]
\definecolor{sea}{HTML}{18547A}
\definecolor{earth}{HTML}{99411F}
\foreach \j in {0,...,3}{
 \pgfmathtruncatemacro{\a}{3-\j}
 \foreach \k in {0,...,\a}{
 \node (v\j\k) at (-\j,\k) {$U_{\j,\k}$};
 }}
\foreach \j in {1,...,3}{
 \pgfmathtruncatemacro{\a}{3-\j}\pgfmathtruncatemacro{\b}{\j-1}
 \foreach \k in {0,...,\a}{
 \pgfmathtruncatemacro{\c}{\k+1}
 \draw[->,sea,thick] (v\j\k)--(v\b\k);
 \draw[->,earth,thick] (v\j\k)--(v\b\c);
 }}
\node[align=left,anchor=west] at (-3.59,2.87) {\textcolor{sea}{$\partial$ evaluates one argument.}\\[3pt]\textcolor{earth}{$\delta$ sets a singleton aside.}};
\foreach \a/\b in {1/1,2/2,3/1,4/3,5/4}{
 \node (l\a) at (\ifnum\a>3 1.64+.78*\b\else 1.1+.64*\a\fi,2.75) {$\ifnum\a=3 *\else\ifnum\a>3 a_{\the\numexpr\a-3\relax}\else\a\fi\fi$};
 \draw[->,sea] (l\a)--(1.64+.78*\b,1.52);}
\foreach \a in {1,...,4}{
 \node[draw=sea,circle,inner sep=3pt] at (1.64+.78*\a,1.22) {$P_{\a}$};}
\draw[earth,densely dashed,thick] (3.63,.78) rectangle (4.33,3.13);
\node[align=center] at (3.27,.12) {$a_1$ is alone at $P_3$.\\It can be deleted.};
\end{tikzpicture}
\caption{Four sites before the two coordinate equations. The column indexed by $j$ has degree $-j$. The sloping arrows preserve $j+k$. On the right $C=\{1,2,*\}$ and the two auxiliary arguments alternate. Moving $P_3$ past $P_4$ in the deletion contributes a minus sign.}
\end{figure}

\subsection{Support and depth}

\begin{lemma}\label{coreacyc}
The cohomology of $K_m$ is supported over the origin of the symmetric power of the plane and is concentrated in degree zero.
\end{lemma}
\begin{proof}
The invariant polynomials of the $m$ sites act using all active and set-aside sites together. The terms are finite over this ring by evaluation. The coordinates on the core commute with its action and the differential. Besides $x_*,y_*$ the following operators are null-homotopic, for every plane polynomial $g$:
\[
             \sum_{i\in S}c_i(g(i)-g(*)).
\]
Indeed insert $g-g(*)$ by the alternating sum of omissions used for $e\wedge$, multiplying at the omitted argument. This stays in $\ker\iota_*$ and anticommutes with deletion by the same singleton calculation. Its anticommutator with $\partial$ is the displayed multiplier. Consequently on cohomology every core point is at zero set-theoretically. Interpolate at any distinct nonzero value and use the subset-sum hypothesis.

We give the support argument for the other sites in detail. Work locally with two separated groups of sites, one containing the origin and the other of size $b>0$ away from the origin. This can be done on the \'etale cover of the symmetric power specifying the two groups, or in the completion at the given cycle. The coordinate of each core label belongs to the first group on the part still under consideration. The separated algebras have complementary idempotents. For example, use a linear form with disjoint sets of values on the two groups and the Chinese remainder theorem on the two monic factors of its characteristic polynomial. Apply the idempotents to each mark and then alternate. For a fixed distribution of the labels the module factors as the tensor product of the corresponding determinant modules. Indeed a nonzero determinant uses the requisite number of labels in each group, in which case it factors up to its reordering sign. All products occur by concatenation, and injectivity follows from the description by evaluations. This argument also applies with free sites in either group. Formally one first splits the finite choice of active and free subcycles by the numbers in the two groups, and then splits assignments on the active subcycle. All constructions commute with the indicated flat base change.

In the group away from zero the only labels are auxiliary. If $h$ sites there are active, precisely $h$ labels must occur, since the assignment is onto and repeated arguments give zero. On bijections the determinant is the orientation sign, so alternation on those labels gives $\Sym^h A$. The other $b-h$ sites give $\bw^{b-h} A$. On these factors the differential is
\[
   \Sym^h A\otimes\bw^{b-h}A\longrightarrow
             \Sym^{h-1}A\otimes\bw^{b-h+1}A .
\]
It removes one symmetric entry and wedges it into the second factor. Indeed evaluation at a core label acts only in the first group. The unit splitting and $\phi_*$ quotient concern that group as well. With unnormalized shuffle sums for combining the groups, restriction at the first argument takes the first symmetric entry, followed by exterior multiplication. This differs from the usual Koszul differential by the nonzero factor $1/h$ up to orientation signs. The complex is contractible: move one exterior entry back by the signed sum over its positions. For the usual normalizations the anticommutator is multiplication by $b$. Both maps preserve the action of functions symmetric in these $b$ sites because they only regroup tensor factors. Thus contraction persists after the base change. Alternatively filter by degree in the group at zero and take this cohomology first. If there is no site at zero the core already has empty support. This proves the support assertion. Here one may take a filtration by the number of auxiliary arguments in the first group. The terms preserving that number include deletion in the second group, while evaluation and deletion in the first group lower it. One can take the coordinate Koszul differential last.

The active module has depth at least $d+1$ at the origin by Theorem~\ref{flat}. To compare the ideals, adjoin the marked even coordinates to the ring of symmetric site functions acting on this module. The result is finite since each coordinate satisfies its monic site polynomial. All marked coordinates lie in the radical of the extended site-origin ideal. The regular sequence of Theorem~\ref{flat} therefore gives the asserted local cohomology bound for that ideal. Equivalently use the commuting scheme calculation in \eqref{loc} and the two translation coordinates. Each free site adds two to the depth by the tensor product of the local cohomology complexes. The inverse image of the origin under addition of effective cycles is the product of the origins. Alternation and the two splittings preserve this lower bound. Hence the term at $(j,k)$ has depth at least $d+1+2k=m+1+k$. The lowest degree after the two Koszul generators is $-j-2\ge-d-1$. Apply local cohomology at the site origin to the total complex. By the support assertion this gives the complex back in the derived category. By the termwise lower bounds it has no negative cohomology, as desired.
\end{proof}

\subsection{The quotient in degree zero}

\begin{lemma}\label{corequot}
Put $p=n-m$, allowing $p=-1$. With the sign twist on $S$ restored, in $\phi$-degree $f$ we have
\[
      \sgn_S\otimes H^0(K_m)_f\simeq
       R_n(c)_{p,f}\oplus R_n(c)_{p+1,f},
\]
where an exterior degree outside its range gives zero.
\end{lemma}
\begin{proof}
We first explain which relations reach $U_{0,0}$. For one auxiliary label $a$, before either splitting, restriction to a singleton maps onto
$D(d-1,C)\otimes A$ when $d>1$. Its kernel is generated by the determinants entirely in $C$, with arbitrary polynomial coefficients on $C$ and $a$. In fact modulo these generators every determinant uses $a$. Adjoin $a$ last to lift the smaller presentation. Each relation \eqref{basic} lifts by adjoining $a$ to the list, the additional term being a core determinant. This proves both assertions. At $d=1$ the same kernel statement follows by exchanging $a$ with a core label using $g=1$.

Consequently $\delta:U_{1,k-1}\to U_{0,k}$ is onto for $k>0$. We also have
\begin{equation}\label{endexact}
 \ker(\delta:U_{1,k}\to U_{0,k+1})
             =\delta U_{2,k-1}\qquad(k>0).
\end{equation}
Use zero for an absent term. To check this first omit the splittings. Restrict the single argument to a singleton before wedging its coefficient with the $k$ free entries. The kernel of
$A\otimes\bw^k A\to\bw^{k+1}A$ is the image of
$\Sym^2 A\otimes\bw^{k-1}A$ by the Koszul differential, with the super signs. These images lift by adjoining two auxiliary labels to the smaller determinant, alternating the labels and symmetrizing their two coefficients. On the double singleton the two signs cancel. This step is needed only for $d>1$. After subtraction we have a core determinant with an arbitrary coefficient in the single argument. Adjoin one further argument to the determinant, put one of the free factors on it and alternate the two arguments. On restricting the first to a singleton only the term having that argument in the determinant survives. This gives the desired lift, also at $d=1$. The projection $1-(e\wedge)\iota_*$ commutes with $\delta$, and we can take the split odd quotient throughout. For the latter assertion a cycle modulo $\phi_*$ lifts to a cycle by the splitting using simultaneous odd translation on \emph{all} $m$ sites, including the free ones. That translation commutes with deletion.

Eliminate the summands $U_{0,k}$ with $k>0$ by the surjections just proved. To check the relations left on $U_{0,0}$, suppose $(\partial+\delta)v$ lies there, $v\in\bigoplus_k U_{1,k}$. Its highest nonzero component $v_k$ satisfies $\delta v_k=0$. For $k>0$ subtract a boundary from $U_{2,k-1}$ using \eqref{endexact} and descend. Thus the remaining relations come from $\partial$ on the one-argument kernel at $k=0$. The two coordinate equations can be imposed last, since taking the zeroth cohomology of a nonpositive complex is right exact.

On a core determinant times $g(a)$, projection to $\ker\iota_*$ replaces $g(a)$ by $g(a)-g(*)$. Consequently the remaining relations, after $x_*=y_*=\phi_*=0$, are precisely
$\sum_{i\in S}c_i g(i)$ for $g\in A_+$. The determinant presentation, twisted back, has $\theta$-degree $N-m=p+1$. Eliminate $\theta_*$ by $\sum_{a\in C}\theta_a=0$. For positive $g$ the remaining mixed relations are $\sum_{i\in S}\theta_i g(i)=0$. Replace $\theta_i$ by $c_i\theta_i$ in these equations. The common translation of all the new $\theta_i$ preserves the ideal by the pure equations. Thus their weighted mean is a free exterior generator, and quotienting by it gives $R_n(c)$. Its two contributions are the displayed summands.
\end{proof}
\subsection{Cancellation in the character}

\begin{proof}[Proof of Theorem~\ref{full}]
Write $\mathcal A$ for the graded superalphabet of $A$, so that
$p_l[\mathcal A]=(1-(-u)^l)/((1-q^l)(1-t^l))$ and put
$F_d=h_d[Z\mathcal A]$. First compute the alternating sums for unit weights. Since each term of the complex is independent of the weights, the same calculation restricts to the stabilizer for any allowed weights. In the calculation below we include the sign twist on $S$.

Fix $r=j+k\le m-1$. Before the two splittings the sum with signs $(-1)^k$ is
\begin{equation}\label{auxcancel}
 \sum_{k=0}^r(-1)^k e_k[\mathcal A]\,
 h_1^\perp h_{r-k}^\perp\Theta_{e_{N-m+r}}F_{m-k}
     = h_1^\perp\Theta_{e_{N-m}}\Delta_{e_r} F_m.
\end{equation}
Indeed in Theorem~\ref{theta} the twist on the auxiliary labels turns alternation into invariants, and restriction by one label retains $*$. The skew identity \cite[Theorem 4.2]{DR} is
\[
 h_j^\perp\Theta_{e_l}
      =\sum_{a=0}^j \Theta_{e_{l-a}}\Delta_{e_a} h_{j-a}^\perp .
\]
Since $h_i^\perp F_d=h_i[\mathcal A]F_{d-i}$ for $i\le d$, the coefficient for fixed $a$ contains
$\sum_k(-1)^k e_k[\mathcal A] h_{r-a-k}[\mathcal A]=\one_{a=r}$.

Passing to $\ker\iota_*$ divides the generating function in $r$ by $1+z$ with $z$ marking $r$. Indeed the complementary summand is unit insertion from the kernel with one fewer argument. Only $r\le m-1$ is required, so this division uses no endpoint outside \eqref{auxcancel}. It removes the unit cell, replacing $\Delta_{e_r}$ by $\Delta'_{e_r}$. The odd quotient divides by $1+u$. Restoring cohomological signs multiplies the sum at $r$ by $(-1)^r$, and the two coordinate equations contribute $M$. By Lemmas~\ref{coreacyc} and~\ref{corequot} this gives
\begin{equation}\label{adjacent}
 \Frob (R_n)_{p,f}+\Frob (R_n)_{p+1,f}
   =h_1^\perp\Theta_{e_{p+1}}G_{m,f},\quad
 G_{m,f}=\sum_{\rho\vdash m}\frac{M\Pi_\rho}{w_\rho}
       e_{m-1-f}[B_\rho-1]\Ht_\rho ,
\end{equation}
where $\Pi_\rho=\prod_{\beta\ne1}(1-\beta)$ over the noninitial cells. Here we used $F_m=\sum_\rho\Ht_\rho\prod_{\beta\in B_\rho}(\beta+u)/w_\rho$ from Theorem~\ref{theta}. All operations hold degree by degree in $q,t$.

It remains to remove the distinguished label. Put $a=m-1-f$. We claim
\[
 \Delta_{e_1}G_{m,f}=\Delta'_{e_a}e_m,\qquad
 h_1^\perp G_{m,f}=\Delta'_{e_{a-1}}e_{m-1}\quad(m>1)
\]
where the first equality holds also at $m=1$. The first follows from the expansion of $e_m$ in \cite[(104)]{DIVpre}. To see the second, for $\mu\vdash m-1$ write
$e_1\Ht_\mu=\sum_{\rho\gtrdot\mu}d_{\rho\mu}\Ht_\rho$ and set $\beta=B_\rho-B_\mu$ in each summand. The two Pieri sums needed are
\[
 \sum_\rho d_{\rho\mu}(1-\beta)=0,\qquad
 \sum_\rho d_{\rho\mu}(1-\beta)\beta=M B_\mu .
\]
Indeed evaluate the product at $1-v$ and cancel $\Ht_\mu[1-v]$ to get
$\sum d_{\rho\mu}(1-v\beta)=1-v$. Next evaluate at $M$ using
$\Ht_\rho[M]=M B_\rho\Pi_\rho$ and $\Pi_\rho=(1-\beta)\Pi_\mu$.
The first sum cancels the $B_\mu$ term in $B_\rho$. These evaluations follow from \cite[(100), (103)]{DIVpre}.

The coefficient of $\Ht_\mu$ in $h_1^\perp\Ht_\rho$ is $w_\rho d_{\rho\mu}/(M w_\mu)$ by adjunction. Thus the coefficient in $h_1^\perp G_{m,f}$ is
\[
 \frac{\Pi_\mu}{w_\mu}
 \sum_{\rho\gtrdot\mu}d_{\rho\mu}(1-\beta)
   \big(e_a[B_\mu-1]+\beta e_{a-1}[B_\mu-1]\big)
   =\frac{M B_\mu\Pi_\mu}{w_\mu}e_{a-1}[B_\mu-1].
\]
This proves the claim. At $p=-1$, \eqref{adjacent} now gives the one-exterior character directly.

For $m=1$ the skew is a scalar, killed by every positive Theta operator. Apply the one-letter skew identity in \eqref{adjacent} for $p\ge0$. Its right side is the sum of the two proposed answers, using \cite[Theorem 3.1]{DIV}. Now descend from $p=n$, where the linear $\theta$ relation gives zero. The same descent holds on each weight stabilizer. Indeed in the second summand one applies $\Theta_{e_{p+1}}$ to $h_1^\perp G_{m,f}$, and in the first one applies $\Theta_{e_p}$ to $\Delta_{e_1}G_{m,f}$. With $p=n-1$ the second summand vanishes, and the first is supported at $f=0$. Finally the graded presentation matrices have constant rank over the reduced open parameter space, so each component is locally free. Only finitely many components occur by the character equality.
\end{proof}

\begin{corollary}\label{rowall}
For any number of ordinary rows, the multiplicity of every Schur functor $s_\lambda$ with $\lambda_3\le2$ in the diagonal coinvariants is determined in every rank by Theorem~\ref{full}. For allowed weights its label character restricts to the weight stabilizer. In particular the entire character series in two even and two odd variables has nonnegative integral coefficients in the basis
\[
             s_\lambda[q+t-\varepsilon(u+v)]s_\mu[Z],
             \qquad p_l[\varepsilon]=(-1)^l .
\]
\end{corollary}
\begin{proof}
In each degree polarize all the row variables, then take the tensor power with permutation signs on the odd factors. This commutes with the images generating the weighted ideal because taking coinvariants of a finite group in characteristic zero is an exact functor. An ordinary Schur function survives signed evaluation if and only if $\lambda_3\le2$. Its highest even degree comes from the first two rows, with coefficient the Schur function of the transpose of the remaining rows in the two odd variables. These leading terms are distinct, giving a triangular extraction in decreasing even degree. The coefficients are the ordinary Schur multiplicities before specialization.
\end{proof}

As an application, take $n+1$ labels of weights $(1,\ldots,1,-1/z)$, with $z\ne0$ and $kz\ne1$ for $1\le k\le n$. Eliminate the last column using the linear equations. On $n$ columns the resulting relations in every order $a\ge2$ are
\[
             \sum_i X_i^{\otimes a}=z^{a-1}\Big(\sum_i X_i\Big)^{\otimes a}.
\]
Thus in all degrees on $\lambda_3\le2$ the character is restriction from $n+1$ labels, independently of $z$. The same argument does not specialize to $z=0$ since the last weight has a pole.

\subsection{Young subgroups and parking functions}

Let $b=(b_1,\ldots,b_l)$ be a weak composition of $n$, and suppose the weights are constant on each of its consecutive blocks. Let $P_{p,f}(b)$ count parking functions of content $b$ with $p$ decorated rises and $f$ decorated contractible valleys, with weight $q^{\mathrm{dinv}}t^{\mathrm{area}}$ in the conventions of \cite[Section 2]{Bai}. Set this polynomial equal to zero for any negative entry. This convention also applies to a negative exterior index.

\begin{corollary}\label{young}
Under the hypotheses of Theorem~\ref{full} and for $p+f<n$ the Hilbert series of the invariants under $\prod_i\Sn_{b_i}$ is $P_{p,f}(b)$. More generally the multiplicity of $\boxtimes_i S^{\lambda^i}$, for $\lambda^i\vdash b_i$, is
\[
 \sum_{(\pi_i)}\left(\prod_i\sgn(\pi_i)\right)
  P_{p,f}\big((\lambda^i_j-j+\pi_i(j))_{i,j}\big),
\]
where each permutation acts on the row indices of its partition. In particular this gives the Hilbert series of every isotype on the full stabilizer after multiplication by the dimensions of its Specht modules.
\end{corollary}
\begin{proof}
Sum \cite[Theorem 1.4]{Bai} over the touch statistic and use Theorem~\ref{full}. The coefficient of the monomial of content $b$ is the Hall pairing with $\prod_i h_{b_i}$. Frobenius reciprocity proves the first statement. For the second pair with $\prod_i s_{\lambda^i}$ and expand the Jacobi--Trudi determinants.
\end{proof}

\section{Invariants on any number of labels}\label{sec:omissions}

Fix $n=m+p$ with $m\ge1$. Let $a$ range from $0$ to $m$, put $j=m-a$ and take $S=[p+a]$. The group $\Sn_j$ permutes the last $j$ labels. On each assignment $\gamma:S\to[m]$ use $U_b=(P_b,\psi_b)$ and $Y_i=U_{\gamma(i)}$. In families with values in $A_m\otimes\bw^a\C^m$ let $Q_{m,a}(S)$ be spanned by
\[
 F(Y)G(U)\,v_I(\gamma),\qquad
 v_I(\gamma)=\bigwedge_{i\in I}\mathbf e_{\gamma(i)},\qquad |I|=a,
\]
where $G$ is symmetric in the sites and $I$ is ordered. For label weights $c_i$ on $S$ and one common weight $b$ on the other labels let $L_c(g)$ act on the component indexed by a set $B$ of $a$ sites by multiplication by
\[
      \sum_{i\in S}c_i g(Y_i)+b\sum_{h\notin B}g(U_h).
\]
It preserves $Q_{m,a}$, since on $v_I$ the sum over $B$ equals the sum over $I$.

\begin{maintheorem}\label{omissions}
There are natural isomorphisms of graded modules
\begin{align*}
 \sgn_S\otimes(D_{n;p,*})^{\Sn_j}&\simeq Q_{m,a}(S),\\
 \sgn_S\otimes(R_n(c)_{p,*})^{\Sn_j}&\simeq
 Q_{m,a}(S)\Big/\sum_{g\in A_+}L_c(g)Q_{m,a}(S).
\end{align*}
The second holds for all nonzero individual weights, including vanishing subsums, with the action on $S$ restricted to their stabilizer. For unit weights the two characters in $\phi$-degree $f$, after removing the displayed sign, are
\[
 h_j^\perp\Theta_{e_p}\Delta_{e_{m-f}} e_m[Z/M],
 \qquad h_j^\perp\Theta_{e_p}\Delta'_{e_{m-1-f}}e_m.
\]
\end{maintheorem}
\begin{proof}
In the determinant presentation take the alternating part on the last $j$ labels. Its values are zero on repeated arguments. Read them on each ordered complement of $B$ and multiply by the sign of the list $B,B^c$, ordering $B$ increasingly. This identifies alternating families with wedge coefficients. All values can be recovered, including zeros on nonsurjections. A determinant on $I$ followed by all $j$ auxiliary labels becomes $v_I$. Every site sum multiplies a determinant by the corresponding sum over its slots. Products of sums span the symmetric functions by expanding over distinct indices. This gives every indicated generator.

To check that these generators exhaust the image, take invariants before imposing the mixed moments. Products of sums on the last $j$ labels, with arbitrary coefficients on $S$, span these invariants. A sum involving $\theta$ can be replaced by the negative sum on $S$ by \eqref{rel}. Thus in degree $p$ only the monomials $\theta_{S\setminus I}$ and sums without $\theta$ on the last $j$ labels are needed. Under the volume pairing these monomials give the determinants just used, up to orientation. The remaining sums become sums on $B^c$, which preserve the indicated span. Injectivity follows from Theorem~\ref{inj}.

Rescale the $\theta$'s to absorb the weights in the mixed equations. All the other moments are $\Sn_j$-invariant, so averaging allows invariant multipliers. They act by $L_c(g)$. The two character statements now follow by restriction and the Hall scalar product.
\end{proof}

In particular, the right hand side has a presentation using only marks. Here are the relations for the first isomorphism, which can also be useful before taking coinvariants. Use formal symbols $[I]$ and formal site sums $P(g)$ linear in $g\in A_+$, with the tensor signs. For an even test function $h\in A_+$ set
\[
 E(z)=\exp\left(\sum_{i>0}(-1)^{i-1}P(h^i)z^i/i\right).
\]
Contract a wedge on $J\subset S$ of size $a+l$ by the $l$ covectors $g_i(Y_s)$, and read the resulting wedges as $[I]$. Multiply this vector by
\begin{equation}\label{length}
       [z^b]E(z)\prod_{s\in J}(1+zh(Y_s))^{-1},
                   \qquad b+l>j .
\end{equation}
These are all relations, with polarization understood.
Indeed the free algebra on formal sums for the last $j$ labels has a basis of sums on distinct indices by inclusion-exclusion. On $j$ labels those of length at most $j$ remain independent by separating the unit from positive functions, and longer ones vanish. The longer sums are the polarized coefficients above order $j$ in the product of $1+z(h+\theta g)$ over those labels. Take auxiliary scalars of either parity so each test is even. After eliminating their $\theta$ sums, this product becomes
\[
 E_{\rm aux}(z)\prod_{s\in S}
    \left(1-\frac{z\theta_s g(Y_s)}{1+zh(Y_s)}\right)
\]
by taking logarithms. Select $l$ odd entries and multiply by $\theta_{S\setminus J}$. On $[I]$, $E_{\rm aux}=E\prod_{i\in I}(1+zh(Y_i))^{-1}$. The $l$ selected denominators give the other factors in \eqref{length}, with the determinant signs from the volume pairing. This elimination is reversible since the eliminated sums occur linearly with coefficient one. It proves the presentation without requiring a description of the ideal of tuples with at most $m$ distinct entries.

\section{Which exterior degrees satisfy the Theta conjectures?}\label{sec:boundary}

Let $\alpha$ have $r$ positive entries, let $d=|\alpha|$ and let $R_{n,\alpha}$ be the part of exterior multidegree $\alpha$ of the invariant quotient with two even rows and any number of odd rows. The quotient uses every positive invariant. Zero entries may be deleted. Write
\[
  T_{n,\alpha}=\left(\prod_{i=1}^r\Theta_{e_{\alpha_i}}\right)
                        \nabla e_{n-d}\qquad(d<n).
\]
The product is independent of the order. The following calculation distinguishes all the cases of \cite[Conjecture 8.3]{DIVpre} within its stated range.

\begin{maintheorem}\label{boundary}
For $d<n$ the identity $\Frob R_{n,\alpha}=T_{n,\alpha}$ at independent $q,t$ holds if and only if $r\le2$. For $0<d<n$ one has
\[
 \left\langle
  (\Frob R_{n,\alpha}-T_{n,\alpha})\big|_{q=t=0},
                  s_{(n-d+1,1^{d-1})}\right\rangle
             =\binom{r-1}{2}.
\]
At $d=n$ the sign multiplicity of the quotient at $q=t=0$ is also $\binom{r-1}{2}$.
\end{maintheorem}

\begin{proof}
Write $C$ for the alphabet of the exterior algebra on one column. It has the unit, the odd letters $u_i$ and a letter $\prod_{i\in I}u_i$ of parity $|I|$ for each larger subset. Thus $p_l[C]=\prod_i(1-(-u_i)^l)$. At $q=t=0$ the character through degree $n$ is
\[
     h_n[ZC]/h_n[C]
\]
by \cite[Lemma 6.10]{H}, polarizing ordinary rows and taking signed tensor powers. Under $Z=1-z$ the coefficient of $(-z)^k$ is $e_k[C]h_{n-k}[C]/h_n[C]$. This specialization detects just the hooks, since $s_{(n-i,1^i)}[1-z]=(1-z)(-z)^i$.

Assume $d<n$. In degree $d$ the coefficient at $k=d+1$ is one for each monomial of that degree. We must choose the unit and $d$ single letters, which can repeat because they are odd. All higher coefficients vanish. At $k=d$ one can omit the unit, or take it and one pair of distinct letters together with $d-2$ singles. These choices give $1+\binom r2$ at $u^\alpha$. The ratio $h_{n-d}[C]/h_n[C]$ has no linear term, so this count is unchanged. If $m_i$ denotes the hook multiplicity at leg $i$, the coefficient at $(-z)^k$ is $m_k+m_{k-1}$. Thus $m_d=1$ and $m_{d-1}=\binom r2$. If $d=n$ the ratio contributes the additional term $-\sum_i u_i$ times the lowest component of $e_n[C]$. The sign coefficient is $1+\binom r2-r$.

We give details of the specialization of the operator, since substituting in the change of Macdonald basis could introduce a spurious singularity. Write $D_iF=[w^i]\operatorname{Exp}[-wZ]F[Z+M/w]$, where $\operatorname{Exp}=\sum_{j\ge0}h_j$. At the origin
\begin{equation}\label{originop}
       \Theta_{e_p}F=\sum_{j=0}^p e_{p-j}D_1^j F,
       \qquad D_1F=[w]\operatorname{Exp}[-wZ]F[Z+1/w].
\end{equation}
Indeed, with $\overline\nabla=(-1)^{\deg}\nabla$ and $P_s$ multiplication by $\operatorname{Exp}[sZ/M]$, the five-term identity \cite[(1.63)]{DR} gives
$\sum_p(-s)^p\Theta_{e_p}=P_{-s}\overline\nabla P_{-s}\overline\nabla^{-1}$ on positive input. Take the parameter of the diagonal operator in that identity to one, cancelling the unit-cell factors. The shuffle formula \cite[Proposition 3.6.1, Lemma 3.4.1]{Sh} gives
\[
 \nabla e_j[Z]^{\bullet}\nabla^{-1}
  =(-1)^j\!\sum_{a_1,\dots,a_{j-1}\ge0}
       (qt)^{\sum a_i}D_{1+a_1-a_0}\cdots D_{1+a_j-a_{j-1}},
       \qquad a_0=a_j=0,
\]
where the bullet denotes multiplication. Here the slope is one. Expand the successive denominators in (51) of that reference in $qt\,x_i/x_{i+1}$, with mode signs as in (35). Normal ordering on $F$ introduces the symmetric translate $F[Z+M\sum x_i^{-1}]$ into the constant term for the vacuum, so the same symmetrization applies. On degree $b$ the suffix after $i$ kills the input for $a_i>b+j-i$. Thus the operators are regular there. The expansion of $e_j[Z/M]$ in products of elementary functions is regular too and specializes to $e_j[Z]$. This proves \eqref{originop}.

Now $\operatorname{Exp}[-w(1-z)]=(1-w)/(1-wz)$, whence
\[
 (D_1F)[1-z]=-(1-z)F[1],\qquad
 (\Theta_{e_p}F)[1-z]=(1-z)(-z)^{p-1}\big(F[1-z]-F[1]\big)
\]
for $p>0$, by summing \eqref{originop}. The input $\nabla e_{n-d}$ becomes $h_{n-d}$ by ordinary diagonal coinvariants. The first operator gives $(1-z)(-z)^{\alpha_1}$. Each succeeding input vanishes at $1$. The product consequently has hook polynomial
\[
             T_{n,\alpha}[1-z]\big|_{q=t=0}
                        =(1-z)^r(-z)^{d-r+1}.
\]
After division by $1-z$, the coefficient at leg $d-1$ is $r-1$. Subtraction proves the difference. Theorem~\ref{full} proves equality in the remaining cases, including the empty product.
\end{proof}

\subsection{The discrepancy on every label at the origin}

One can work simultaneously in every rank greater than $d$. For an alphabet $X$ and a variable $u$ set $E_u(X)=\sum_{h\ge0}u^h e_h[X]$. Use
\[
        JF=[w^0]\operatorname{Exp}[-wX]F[X+1/w],\qquad
        \mathcal B(F)=\operatorname{Exp}[Z]F[Z-1].
\]
Start with $P=1$ and for each exterior variable $u_i$ replace
\[
       P\quad\longleftarrow\quad
        (1+u_i) E_{u_i}(X)(1+u_i J)^{-1}P .
\]
This calculation needs terms only up to the desired multidegree.

\begin{proposition}\label{tails}
For $0<d<n$ the entire difference at $q=t=0$ is the label degree $n$ part of
\[
     [u^\alpha]\,\mathcal B\big(
             \operatorname{Exp}[X(C-1)]-P\big).
\]
It vanishes on all labels of first part at most $n-d$. On the label $(n-d+1,\nu)$ it equals the coefficient of $s_\nu[X]$ in
\begin{equation}\label{firstshape}
 \sum_{\substack{I\subseteq[r]\\ |I|\ge3}}
       (-1)^{|I|-3}e_{|I|-1}[X]
                    \prod_i e_{\alpha_i-\one_{i\in I}}[X] .
\end{equation}
\end{proposition}
\begin{proof}
The first term gives $\operatorname{Exp}[ZC]/\operatorname{Exp}[C-1]$. In degree $n$ of $Z$ and through exterior degree $n$, this is the character already used, since choosing the unit pads any product of positive letters to length $n$.

For the second term the operator $D_1$ at the origin satisfies
\[
                 D_1\mathcal B(F)=-\mathcal B(JF)+F[Z] .
\]
Indeed $\operatorname{Exp}[1/w]=\sum_{j\ge0}w^{-j}=-w\sum_{j\ge0}w^j+\sum_{j\in\mathbb Z}w^j$. In the first term absorb $(1-w)^{-1}$ into $\operatorname{Exp}[-wZ]$ and put $X=Z-1$. In the second, evaluation at $w=1$ cancels $\operatorname{Exp}[Z]$. Coefficients can be taken in each label degree separately. Multiplication by $E_u(Z)$ corresponds to multiplication by $(1+u)E_u(X)$. The degree in $X$ of each coefficient of $P$ is bounded by its exterior degree. Hence the error $F[Z]$ in the displayed identity, and the initial constant in $\operatorname{Exp}[Z]$, affect only label degrees at most the total exterior degree, since each further mode raises both degrees equally. Formula~\eqref{originop} now proves the recursion.

For completeness give a term of $X$-degree $i$ and exterior degree $d$ the difference $d-i$. At difference zero both series inside $\mathcal B$ give $L=\prod_i E_{u_i}(X)$. At difference one the exponential gives $L e_1[X]e_2[u]$, where $u$ is the alphabet of the $u_i$. For $P$, when inserting $u_i$ one obtains the new contribution from $u_i(1-J)$ acting on the previous product. On that product $J$ acts by multiplication by
$\sum_{h\ge0}(-1)^h e_h[X]e_h[u_1+\cdots+u_{i-1}]$, by constant term extraction. Thus the difference-one term of $P$ is
$L\sum_{h\ge1}(-1)^{h-1}e_h[X]e_{h+1}[u]$.
Subtracting gives \eqref{firstshape}. Finally the label degree $n$ term of $\mathcal B(s_\eta)$ is the Jacobi--Trudi determinant for $(n-|\eta|,\eta)$, by expansion along the first row. Straightening can only increase the first entry or kill the determinant. This proves the two assertions for the first part, also when $n$ is close to $d$.
\end{proof}

In particular the difference on hooks of leg $d-1$, considered as a symmetric function of the exterior alphabet, is $s_{(d-2,1,1)}[u]$ for $3\le d<n$. Indeed a semistandard hook of this shape and weight $\alpha$ is determined by choosing the two entries below the top left cell from the $r-1$ letters larger than the smallest one.

\subsection{The character for an arbitrary number of exterior alphabets}

Here is one replacement for the failed product, including degrees $d\ge n$. It computes each coefficient by scalar operations with determinants of order $n$. It can be used with arbitrary column weights $c$, even if a subsum vanishes. We give the construction directly for the quotient.

Use formal symbols $[B]$ for matrices with $[B][C]=[BC]$, and put
\[
  L=\sum_{i,j}c_i\overline{c_j}\big([I+E_{ij}]-[I]\big),
  \qquad
  f([B])=[q^a t^b u^\alpha]\,
    \frac{\prod_i\det(I+u_i B)}{\det(I-qB)\det(I-tB)} .
\]
Here $E_{ij}$ is the matrix unit. Extend $f$ linearly. For an irreducible character $\chi$ of a group $G$ preserving the weights use permutation matrices $g$ and set
\[
 p_l=\frac1{|G|}\sum_{g\in G}\overline{\chi(g)} f([g]L^l).
\]
\begin{proposition}\label{arbitraryodd}
In multidegree $(a,b,\alpha)$ the multiplicity of $\chi$ is
\[
     p_0-\deg_z\left(
       \exp\left(\sum_{l=1}^{p_0}(-1)^{l-1}p_l z^l/l\right)
                          \bmod z^{p_0+1}\right).
\]
One may use any number of commuting rows by adjoining the corresponding determinant factors to the denominator.
\end{proposition}
\begin{proof}
Polarize in $a+b+d$ positions, taking symmetric or alternating projections within the rows. Before projection act by $[B]\mapsto B^{\otimes(a+b+d)}$. Expanding $L$ gives a sum over all nonempty subsets of positions. On a subset of size $h$ the map is $v_h v_h^*$ with $v_h=\sum_i c_i e_i^{\otimes h}$, and it is the identity elsewhere. Its image inserts the moment on those letters. The sum is positive semidefinite, so its image is the sum of the images, precisely the ideal in the multilinear component. It commutes with the row projections and the label group. Projection therefore gives the defining relations in the requested degree, including the exterior signs. The trace of $[B]$ there before division is $f([B])$. Thus the $p_l$ are the traces of powers on the multiplicity space. The truncated exponential is $\det(1+zL)$ there, whose degree counts the nonzero eigenvalues. Subtracting gives the quotient multiplicity.
\end{proof}

\section{Independent weights for the four kinds of moments}\label{sec:rigid}

Consider now a larger parameter space. With $X_i$ denoting all coordinates other than $\theta_i,\phi_i$, impose
\begin{equation}\label{fourweights}
 \sum_i c_i h(X_i),\quad \sum_i a_i\theta_i h(X_i),\quad
 \sum_i b_i\phi_i h(X_i),\quad \sum_i d_i\theta_i\phi_i h(X_i).
\end{equation}
Here $h$ ranges over all polynomials, with $h(0)=0$ required only in the first sum. Write $G$ for the simultaneous stabilizer. We first take $X$ to consist of two commuting rows.

\begin{maintheorem}\label{rigidity}
For $n\ge4$ the character of \eqref{fourweights} is the restriction of Theorem~\ref{full} in every degree if and only if every nonempty subsum of $c$ is nonzero, all $a_i,b_i$ are nonzero and
\[
                       \frac{c_i d_i}{a_i b_i}
                   \quad\text{is a common nonzero scalar.}
\]
The same criterion is necessary even for equality of multigraded dimensions. Once the first three lists meet the stated conditions and the mixed form on the linear quotient is nonsingular, a failure is detected already in degrees $(2,0,1,n-2)$.
\end{maintheorem}

We compute the whole component giving this test. Use $N=n-1$ and normalize $a_i=b_i=1$ by scaling the exterior variables. Put $w_i=d_i/(a_i b_i)$ for the resulting mixed weights. Write $J_N$ for the all-ones matrix and assume
\[
              H=\operatorname{diag}(w_1,\ldots,w_N)+w_nJ_N
\]
is invertible. If a $w_i$ vanishes there can be only one, and we take it last. For any list $v$ of nonzero total $v_+$ put
\[
    Q_v(z)=\sum_{i\le N}v_i z_i^2-
            \frac{(\sum_{i\le N}v_i z_i)^2}{v_+},
     \qquad Q(z)=z^tH^{-1}z .
\]
If all $w_i\ne0$ then $Q=Q_{(1/w_i)}$. Otherwise $Q=\sum_{i\le N}z_i^2/w_i$.

For $h\ge1$ let $V_h$ be the functions on the nonempty subsets of $[N]$ spanned by $x_J(I)=\one_{J\subseteq I}$ for $1\le |J|\le h$. Evaluate the quadratics at the indicator vector of $I$. Write $M_h$ for the permutation representation on $h$-subsets of $[n]$, with zero outside $0\le h\le n$.

\begin{theorem}\label{subsets}
Allow an arbitrary superspace $W$ of additional rows $X$. Suppose $n\ge2$ and $c_+\ne0$. In bidegree $(1,n-2)$ the component of $X$-degree $l$ is, up to the label sign,
\begin{equation}\label{bool}
 \Sym^l W\otimes
 \begin{cases}
 V_2,& l=0,\\
 V_3/QV_1,&l=1,\\
 V_{l+2}/(QV_l+Q_c V_l),&l\ge2.
 \end{cases}
\end{equation}
The label action on $V_h$ is by changing the root $n$ in homogeneous differences of degree $h$, as described below. Under the conditions of Theorem~\ref{rigidity}, at any $n\ge2$, the answer including the sign is
\[
             \Sym^l W\otimes\sgn_n\otimes M_{l+2}
\]
restricted to $G$. In particular
\[
 \Theta_{e_1}\Theta_{e_{n-2}}e_1=
       \sum_{l=0}^{n-2}h_l(q,t)e_{l+2}[Z]e_{n-l-2}[Z].
\]
\end{theorem}

\begin{proof}
First take ordinary rows. Eliminate $\theta_n,\phi_n$ by the two linear equations. The constant mixed equation is $\sum_i t_i\phi_i$ with $t=H\theta$ on the first $N$ labels. Use the ordered exterior volume of these $\phi$'s to write their products of degree $N-1$ as $u_j$, with $\phi_i u_j=\delta_{ij}\,\mathrm{vol}$. This volume accounts for the sign. Before the positive-degree moments the component is generated by $t_i u_j$ with the only relations
\[
                         t_i u_j=t_j u_i.
\]
Indeed multiply the mixed equation by the complements of two $\phi$'s.

In each additional row use $z_i=X_i-X_n$ and eliminate $X_n$ by the first moment. The linear $\phi$ moments impose $z_i u_j=z_j u_i$ with any $t$ factor. Hence the label indices on the two generators and the $l$ polynomial entries can be permuted arbitrarily, using the $u$ index to exchange any two. Before the other equations this gives $\Sym^l W$ times all degree $l+2$ forms in $N$ letters. Explicitly replace $t_i,u_i$ by $z_i$, retaining separately the symmetric product of the row indices. The inverse chooses any two of the indices for $t,u$. This explains why calculations on a single row suffice after this step.

In the three sums involving odd coordinates we may translate the test polynomial by $X_n$, using lower orders to expand in either direction. Set $z_n=0$. The quadratic $\phi$ moments now impose
\[
                       z_i z_j(z_i-z_j)=0.
\]
They give all multiples in the required degree since the unused $t$ index is arbitrary. Higher $\phi$ moments follow. These cubics identify all monomials of a given positive degree with the same support, by transferring exponent between two present letters. Their evaluations $x_J$ are independent by inclusion-exclusion, so the degree-$h$ space is precisely $V_h$. In these coordinates $w_i\theta_i=t_i-L$ for $i\le N$, where $L$ is independent of $i$ by the definition of $H$. The positive mixed moments give
$z_i^b z_j(z_i-L)-z_j^b z_i(z_j-L)$ for $b\ge1$, already zero on the indicator vectors.

The order-one $\theta$ moment gives $Q$ times arbitrary forms of degree $l$ when $l\ge1$. Every higher order replaces one $z_i$ by $z_i^b$, with the same values on indicator vectors, leaving at least the factor from $u$. The quadratic even moment gives $Q_c V_l$ for $l\ge2$. For order $b\ge2$, put $s=\sum_{i\in I}c_i/c_+$. The even moment on the indicator vector is
\[
 c_+s(1-s)\big((1-s)^{b-1}+(-1)^b s^{b-1}\big).
\]
The first factor is $Q_c$ there and the parenthesis has degree at most $b-2$. Its remaining multiplier has positive degree $l+2-b$ before evaluation. This proves \eqref{bool}. Polarization with signed tensor powers gives precisely the super symmetric power for arbitrary $W$.

For the label action, the coefficient vectors of $\sum z_i\phi_i$ and $\sum t_i\phi_i$ transform contragrediently to the $\phi$ basis, as does $u$ after the sign is removed. Evaluate $z_i=(y_i-y_n)/2$ on $y\in\{1,-1\}^n$. Homogeneity gives parity $h$ under simultaneous reversal. These functions vanish on the two constant vectors and are determined by $y_n=-1$. They lie in the span of squarefree characters $\prod_{i\in J}y_i$ with $|J|\le h$ and $|J|\equiv h\pmod2$, subject to one linear equation of vanishing. Equality follows by dimension, since
\[
     \sum_{i=1}^h\binom{n-1}i
           =\sum_{j\ge0}\binom n{h-2j}-1
\]
with out-of-range binomials zero. Thus $[V_h]=\sum_{j\ge0}[M_{h-2j}]-[\one]$. Under compatibility $Q$ is proportional to $Q_c$ and does not vanish on a nonempty subset, so multiplication is injective. Subtracting the characters proves the formula, including $l=0$. Apply Theorem~\ref{full} to obtain the Theta evaluation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rigidity}]
A zero subsum gives a moving even point and hence infinite dimension. If the $a$ list vanishes, even its linear equation is lost. If its support is nonempty and proper, take $\theta$-degree $n-1$ and $\phi$-degree zero. Multiplication into the top exterior power imposes in each linear row just equality of the coordinates on that support, in addition to the even moment. Indeed eliminate one supported $\theta$ and multiply the remaining moment by each complementary product. A nonzero linear component survives, whereas for full support only constants remain. The same applies to $b$. In degree $(1,N)$ with no even variables the relations on $\theta_i\,\mathrm{vol}$ are the rows of $H$, obtained by multiplying the mixed equation by all but one $\phi$. The dimension is $N-\operatorname{rank}H$, so singularity is detected in this degree.

Now use $l=2$ in \eqref{bool}. Since $Q_c$ never vanishes, equality of dimensions requires multiplication by $Q/Q_c$ to preserve $V_2$. For $i\ne j$ the only functions in $V_2$ supported on supersets of $\{i,j\}$ are multiples of $x_{\{i,j\}}$, by evaluating on singletons and pairs. The ratio is therefore constant on sets of size at least two, using the full set. Its product with $x_{\{i\}}$ is affine in the other indicators on sets containing $i$. As $N\ge3$, its values with one and two other entries force the same constant also on the singleton. Thus $Q=\gamma Q_c$ as forms, since their values on singletons and pairs determine them. Here $\gamma\ne0$. The inverse of the matrix of $Q_c$ is $\operatorname{diag}(1/c_i)_{i\le N}+J_N/c_n$. Comparing inverses proves the condition on every $w_i$. Conversely rescale the odd variables to give weights $c_i$ in both single-odd sums. The remaining mixed weights differ from $c_i$ by a common factor. Apply Theorem~\ref{full}.
\end{proof}

\begin{corollary}\label{smallweights}
Retain the conditions on $c,a,b$. For $n=1$ the mixed weights are immaterial. For $n=2$ one needs just invertibility of $H$. For $n=3$ one needs invertibility and at least two nonzero values of $Q$ on the three nonempty subsets of $[2]$.
\end{corollary}
\begin{proof}
The arguments for the first three lists still apply. In rank two the mixed equation kills the only mixed component. In rank three invertibility kills every mixed degree except $(1,1)$ by elementary exterior multiplication. In \eqref{bool} the terms $l\ge2$ vanish because $Q_cV_l$ is the full function space. At $l=1$ any two indicator vectors are independent. Thus the criterion is necessary and sufficient for dimensions. To see character equality, keep the stabilizer fixed as a subgroup and interpolate the normalized mixed list linearly to $(1/c_i)_i$. The good parameters are a nonempty Zariski open subset of the line containing both endpoints. In each degree the total dimension is constant there. Each isotypic dimension is upper semicontinuous, so all are locally constant. The open set is irreducible.
\end{proof}

\section{Ideals of diagonals with two odd coordinates}\label{sec:cofac}

The presentation in Section~\ref{sec:omissions} allows symmetric functions of the sites. If the coefficients use only marks, one can ask whether the ideal of evaluations on at most $d$ sites is generated by alternants on $d+1$ slots. We prove this for $d\le4$. The extra step concerns a coefficient linear in one odd row.

Let $A=\C[x,y]\otimes\Lambda(\phi)$. For a set $S$ write $A(S)=A^{\otimes S}$ with the tensor signs, and denote its points by $Y_j$. A map $\gamma:S\to[d]$ substitutes $P_{\gamma(j)}$ at $Y_j$, in all coordinates. For an ordered set $J$ put
\[
 D_J(g_1,\ldots,g_l)=\sum_{\pi\in\Sn_l}\sgn(\pi)
                    \prod_{a=1}^l g_a(Y_{j_{\pi(a)}}),\qquad |J|=l ,
\]
with products in the displayed order. The empty minor is one. For this section $P_b$ denotes the entire site including its odd coordinate, except when indicating the Procesi bundle.

\begin{lemma}\label{diag}
For $1\le r<k$, the ideal $\bigcap_{\gamma:[k]\to[r]}\ker\gamma_*$ is generated by the $D_J$ with $|J|=r+1$. The assertion holds also on setting the odd coordinate to zero.
\end{lemma}
For $r=k-1$ in the ordinary plane this is Haiman's big diagonal theorem \cite[Corollary 3.8.3]{Ha1}. Here we allow all the multiplicity patterns with at most $r$ entries, and impose equality of the odd entries as well.

\begin{proof}
We recall the determinant theorem of \cite[Lemma 2.2 and Theorem 3.7]{H}. Consider families of polynomials on $d$ ordered plane points $P_1,\ldots,P_d$, indexed by maps $\gamma:[k]\to[d]$. Regard their coordinates as the coefficients of $e_{\gamma(1)}\otimes\cdots\otimes e_{\gamma(k)}$. For each pair $i,j$ use $e_i+e_j,e_i-e_j$ in place of $e_i,e_j$. A coefficient involving $h$ differences must belong to the $(h-1)$st power of the diagonal ideal $(x_i-x_j,y_i-y_j)$ for $h>0$. Among families satisfying these conditions, those supported on surjections are generated by
\[
 \delta_{T}(\gamma)=\det(\one_{\gamma(s)=i})_{s\in T,\,1\le i\le d},
                   \qquad |T|=d ,
\]
over polynomials in the $P_i$ and the $P_{\gamma(s)}$.

Suppose $F$ vanishes under all maps with fewer than $d$ values. In the family $\gamma_*F$ on $d$ points, take coefficients of the exterior monomials in $\phi_1,\ldots,\phi_d$. They satisfy the stated conditions. Indeed for a product of one-site functions every difference in the tensor expansion contributes a factor in
\[
              (x_i-x_j,y_i-y_j,\phi_i-\phi_j).
\]
At most one odd difference survives. The determinant theorem therefore writes the family as sums of $\delta_T$ times functions of the $d$ points, with additional factors polynomial in the marked coordinates. Average over permutations of the $d$ points, acting on the assignment as well. The family is invariant and $\delta_T$ changes by the sign, so only the alternating part of the function on the $d$ points contributes. On the support of $\delta_T$ the marked points of $T$ list all $d$ points once. Thus the product with $\delta_T$ is precisely an alternant on $T$ evaluated at the marks. Off this support both sides vanish.

Subtract the resulting polynomials on $k$ sites. The remainder vanishes on every assignment with at most $d$ values. Start at $d=r+1$ and continue up to $k$. Expansion along the first $r+1$ functions expresses each larger alternant in the same ideal. The opposite inclusion follows by interchanging two equal sites. The argument with no odd coordinate is identical.
\end{proof}

\begin{proposition}\label{cofactor}
Let $L_d(S)\subset A(S)^S$ consist of the tuples $F$ satisfying
\begin{equation}\label{fib}
              \sum_{\gamma(i)=b}\gamma_*F_i=0
         \qquad(\gamma:S\to[d],\ b\in[d]).
\end{equation}
It is generated over $A(S)$ by the following vectors, for ordered $(d+1)$-subsets $J=(j_0,\ldots,j_d)$:
\[
       \sum_{a=0}^d(-1)^a{\bf e}_{j_a}D_{J\setminus j_a}(g_1,\ldots,g_d).
\]
Here $\mathbf e_i$ is a formal basis vector. In particular $L_0(S)=A(S)^S$.
\end{proposition}
A generator satisfies \eqref{fib} because its only possibly nonzero terms on $d$ points come from one repeated value, and the two terms cancel. In the converse the main issue is to bound the number of slots needed. We first construct the spaces that give this bound.

\subsection{The nested scheme}
On the nested Hilbert scheme $Y=H_{d-1,d}$ let $B,\widetilde B$ be the tautological algebras from the two Hilbert schemes of the plane, of ranks $d,d-1$ respectively. Write $r:Y\to H_d$ and $p':Y\to H_{d-1}$ for the projections. There is an exact sequence
\[
                0\to\ell\to B\to\widetilde B\to0
\]
where $B$ acts on the line $\ell$ by evaluation at the residual point. For $d=1$ use $\widetilde B=0$. Define the bundle
\[
       \mathcal Q_d(S)=\ell^*\otimes
          \ker\left(B^{\otimes S}\longrightarrow\widetilde B^{\otimes S}\right).
\]
Insertion of the line in position $i$ gives a map $B^{\otimes(S\setminus i)}\to\mathcal Q_d(S)$. On distinct points this puts the residual point in slot $i$. Filtering the sum of the images in any order gives successive quotients
\begin{equation}\label{mixed}
             \widetilde B^{\otimes C}\otimes B^{\otimes D}
\end{equation}
where $C$ consists of the earlier slots and $D$ of the later ones. This follows by splitting the short exact sequence locally.

\begin{lemma}\label{acyc}
Each bundle \eqref{mixed} tensored by $\bw^f B^*$ has vanishing higher cohomology. Its sections are spanned on distinct points by polynomials in the $C,D$ marks, the residual point and symmetric sums over the other $d-1$ points, allowing one exterior coordinate on each point. The $C$ marks take values among the smaller set of points and the $D$ marks among all $d$.
\end{lemma}
\begin{proof}
Write $P_j$ for the Procesi bundle on $H_j$, distinguishing it from a point by context. We use the nested Procesi identity
$\mathbf R r_*(p')^*P_{d-1}=\operatorname{Res}P_d$ with the last label at the residual point \cite[Section 3.8]{Ha1}, \cite[Corollary 4.5]{G}. Under the derived equivalence $\RG(P_{d-1}^*\otimes-)$ the tensor power on $C$ goes to the module $N(d-1,C)$ in degree zero by \cite[Theorem 3.1]{H}. A finite equivariant free resolution over the ordered point coordinates therefore gives a resolution by summands of copies of $P_{d-1}$ with degree shifts. We use the form of the equivalence in \cite[Section 5]{Ha}. These are resolutions of bundles, hence remain exact on pullback.

By projection, the terms after tensoring have the cohomology of summands of
\[
                P_d\otimes B^{\otimes D}\otimes\bw^f B^* .
\]
These are acyclic by \cite[Theorem A]{H}, since $P_d\otimes(\det B)^{-1}$ is the Procesi dual up to sign. Thus the resolved bundle is acyclic and sections lift to the generating term. For $d=1$ this is direct.

For clarity, the generators of $N(d-1,C)$ are the determinants of assignment indicators
\[
       \det({\bf1}_{\gamma(j)=a})_{j\in J,a\in U},
              \qquad J\subset C,\quad U\subset[d-1],\quad |J|=|U|,
\]
times polynomials in the ordered points and marks \cite[Theorem 3.7]{H}. The sections in the preceding display are polynomials in the ordered points and the $D$ marks, including the exterior evaluations, by \cite[Lemma 8.2]{H}. To contract the two descriptions, average over the orderings of the smaller set. This is the dual pairing on distinct points, with the indicators expressed in the dual basis of the ordered idempotents. The coefficient on $U$ alternates, and that on its complement is symmetric. Write symmetric sums on the complement as differences from the full sums. Multiplication by the indicator determinant then evaluates the alternating coefficient at the marks in $J$, up to the normalization of the average. This proves the spanning assertion. All the displayed functions are sections by evaluation on the corresponding algebras.
\end{proof}

Put $Q_d(S)=\bigoplus_f\Gamma(Y,\mathcal Q_d(S)\otimes\bw^f B^*)$. By the filtration and the lemma it has the following description. On $d$ ordered points its components are indexed by $\gamma:S\to[d]$ and a residual value $b$, and are
\begin{equation}\label{qdesc}
                 \sum_{\gamma(i)=b} F_i(P_\gamma;P_1,\dots,P_d).
\end{equation}
The $F_i$ are polynomials on the marks with coefficients symmetric in all $d$ sites. Indeed in the $i$th insertion the residual point is $Y_i$, and sums over the other points can therefore be replaced by sums over all points minus the term at $i$. Conversely evaluation gives these sections. Values on the distinct locus determine sections since $Y$ is smooth and irreducible \cite{ES}.

\subsection{Bounding the number of slots}
Let $ Q^+_d(S)$ denote the subspace of $Q_d(S)$ supported on surjections. We prove simultaneously that
\begin{equation}\label{exact}
          0\to L_d(S)\to L_{d-1}(S)\longrightarrow Q^+_d(S)\to0
\end{equation}
is exact and that Proposition~\ref{cofactor} holds. The arrow on the right is \eqref{qdesc} without any dependence of the coefficients on the sites. Its kernel is given by definition.

For a system $U(S)$ with coordinate multiplication and insertion of unused slots, form the complex $C(U;S)$ by taking
\[
             U(S')\otimes_{A(S')}^{\mathbf L}\C
\]
in additional degree $-|S\setminus S'|$ for each $S'\subseteq S$, with differential inserting the other slots one at a time with the subset signs. Use the usual free resolutions at $x,y,\phi=0$ in each slot, with the resolution for $\phi$ continuing to the left by multiplication by $\phi$. Insertions include the term of degree zero in the new resolution. In a space of tuples an insertion extends by zero in the new component. In $Q_d$ it ignores the added slot. These operations commute with \eqref{exact}. The complex is exact as a construction on short exact sequences. Its zeroth cohomology is the quotient by coordinate multiples and insertions from smaller sets.

\begin{lemma}\label{bound}
For $d\ge1$ one has
\[
         H^j C(Q_d;S)=0\qquad (j>d-|S|).
\]
\end{lemma}
\begin{proof}
Compute on $Y$, using Lemma~\ref{acyc} and the filtration. First use just the even coordinates. For a single slot of $B$ the complex including omission is
\[
           T(B)=\big[B\longrightarrow B^2\oplus\OO
                   \xrightarrow{(x,y,1)} B\big]
                      \qquad(-2,-1,0).
\]
Its last arrow is onto since $1,xB,yB$ span the algebra. The same holds for $\widetilde B$. Thus the tensor powers on $S$ have cohomology in degrees at most $-|S|$. Their termwise surjection has kernel in degrees at most $1-|S|$, by the long exact sequence. After tensoring with $\ell^*$ this kernel is the complex for $\mathcal Q_d$. Tensor also by $\bw^\bullet B^*$.

To include the odd coordinates, filter by the total homological index of the resolutions of the odd variables. For fixed nonzero indices on a subset $J$, those slots are present and have only the even Koszul complex, without omission. This loses at most $|J|$ in the bound, paid for by the negative degrees of the odd resolutions. Only finitely many terms occur in each total degree. Finally $Y$ maps properly to the affine symmetric power with fibres of dimension at most $d-1$. For the punctual fibre use a cyclic pair of nilpotent matrices $X,Y$ of size $d$. If $X$ has $b$ Jordan blocks and centralizer of dimension $c$, nilpotent $Y$ in the centralizer have dimension $c-b$. Indeed, modulo its radical the centralizer is a product of matrix algebras indexed by block sizes, of orders summing to $b$, and nilpotence can be tested there. The orbit of $X$, the cyclic vector and change of basis give dimension at most $d-b$. Choosing the line in the joint kernel adds at most $b-1$. Distinct support points split into factors with one nested factor. Hence taking sections adds at most $d-1$, as required.
\end{proof}

\begin{lemma}\label{restrict}
Assume \eqref{exact} holds for smaller positive $d$. Then
\[
         H^j C( Q^+_d;S)=0\qquad (j>d-|S|).
\]
\end{lemma}
\begin{proof}
Use the restriction complex
\begin{equation}\label{resolution}
 0\to Q^+_d\to Q_d\to Q_{d-1}\otimes A\to
             Q_{d-2}\otimes\bw^2 A\to\cdots\to Q_1\otimes\bw^{d-1} A\to0 .
\end{equation}
The map leaves one more site unused, alternating in the unused sites, with the tensor signs. Equivalently form the subset complex of deletions of ordered sites and take invariants under their permutations.

Here are details of exactness. Filter by vanishing on assignments using fewer than $k$ sites. The leading component on $k$ used sites in $Q_j$ is
\[
                 Q^+_k\otimes(A^{\otimes(j-k)})^{\Sn_{j-k}}.
\]
Indeed coefficients in the unused sites give the indicated restriction by \eqref{qdesc}. To lift for $k<j$, first lift an element of $ Q^+_k$ by \eqref{exact} and use the same polynomials in the marks on $j$ sites. They vanish on fewer than $k$ values. An unused-site power sum is the total sum minus the used sum. Multiplication by a used sum keeps the coefficient in $ Q^+_k$. Induction on the number of unused sums gives every lift. For $k=j$ this is the definition.

On these components the differentials are those of the augmented simplex on $d-k$ unused places, tensored by their copies of $A$ and followed by invariants. Indeed restricting picks one unused place, with the deletion sign. This is exact for $k<d$ by averaging the contracting homotopy, and the initial term accounts for $k=d$. Thus \eqref{resolution} is exact. Applying $C$ and placing $Q_{d-j}$ in degree $j$ proves the assertion by Lemma~\ref{bound}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cofactor}]
Start with $L_0$ and argue by induction on $d$. For $|S|<d$ the surjective part is zero. At $|S|=d$ substitute the list of marks for the list of sites in the symmetric coefficients of \eqref{qdesc}. The resulting vector agrees on bijections. It belongs to $L_{d-1}$, since on a shorter assignment one can fill the unused sites by repeating the assigned points with their multiplicities in the list of marks. The original family vanishes on this assignment as a polynomial identity, also after this specialization. Lemma~\ref{restrict} in degree zero and graded Nakayama now give surjectivity in every size. This proves \eqref{exact}.

By induction $L_{d-1}$ is generated in size $d$. For $|S|>d+1$, the group $H^{-1}C( Q^+_d;S)$ vanishes, so \eqref{exact} gives $H^0 C(L_d;S)=0$. Hence $L_d$ is generated in size at most $d+1$, and it is zero up to size $d$ by testing injections.

\smallskip\noindent\textit{The case of $d+1$ slots.}
Order these slots from $0$ to $d$. Each $F_i$ vanishes when two slots other than $i$ coincide, by taking $i$ alone in its fibre. Thus $F_i$ belongs to the ideal of alternants on $S\setminus i$ by Lemma~\ref{diag}. For $d=1$ use the unit. On $d$ sites let
\[
       E_i(\gamma)=\det({\bf1}_{\gamma(j)=a})_{j\ne i,\,1\le a\le d}.
\]
Each exterior coefficient of the family $\gamma_*F_i$ is $E_i$ times a polynomial in the ordered plane points and the marked plane coordinates. To see this, expand the alternants and, on a bijection of $S\setminus i$, transfer the alternating factor to the ordered sites with the determinant sign. Other factors involving the marks must still be accounted for, including their odd coordinates.

Indeed let the other factors vary on \emph{all} assignments, multiplying them by the alternating factor on the ordered sites. In the indicator tensor expansion for a pair $a,b$, a coefficient with $h$ difference vectors belongs to
\[
       (x_a-x_b,y_a-y_b,\phi_a-\phi_b)^{h+1}.
\]
Each difference gives one factor and the site alternant gives another. Since the odd difference squares to zero, every exterior coefficient belongs to $(x_a-x_b,y_a-y_b)^h$. These are precisely the ordinary polygraph conditions of \cite[Lemma 2.2(b)]{H}. Haiman's polygraph theorem \cite{Ha} therefore writes that coefficient using the even site and marked coordinates. Multiplying back by $E_i$ proves the assertion.

Now $\sum_i\gamma_* F_i=0$. By the presentation of the module on surjections \cite[Corollary 3.8]{H}, the only relation on the $E_i$ apart from individual annihilators is generated by $\sum_i(-1)^iE_i=0$. Apply this to each exterior coefficient. Thus
\[
                 \gamma_* F_i=(-1)^i E_i(\gamma)\,G(P,P_\gamma)
\]
with one common $G$, using exterior variables on the sites and even variables on the marks. Averaging over the sites takes the alternating part of $G$ there. On the support of $E_i$ the other marks list the sites, so this expression is a sum of the cofactor vectors of the theorem with common polynomial multipliers, after substitution.

Subtracting lifts leaves each coefficient zero on all assignments to $d$ points. By Lemma~\ref{diag} these remainders are multiples of full $(d+1)$-alternants. Such an alternant times a single basis vector is a sum of cofactor vectors by the adjugate identity. With odd functions, first make the rows even by separate auxiliary odd scalars and then take their coefficient in order. This completes the induction.
\end{proof}

\begin{corollary}\label{diag2}
On the plane with two odd coordinates the ideal of assignments to at most $m$ sites is generated by $(m+1)$-site alternants in every exterior bidegree $(a,f)$ with $\max(a,f)\ge m$ or $\min(a,f)\le1$. 
\end{corollary}
\begin{proof}
With one odd degree zero apply Lemma~\ref{diag}. In degree one write the element as $\sum_i\theta_i F_i$ in that odd row. Condition \eqref{fib} is precisely vanishing of all its evaluations. The generators in Proposition~\ref{cofactor} are expansions along the row of $\theta$'s. A product of $m+1$ distinct odd entries in either row is itself an alternant divided by $(m+1)!$, which treats degrees above $m$. At $a=m$ the exterior monomials in the first odd coordinate are indexed by $T$. Evaluation replaces each by $d_T$ times the exterior volume of the sites. By Theorem~\ref{inj} every relation is a sum of \eqref{basic}. These are the alternants with $m$ copies of that odd letter and one arbitrary remaining function, divided by $m!$. Exchange the odd letters for $f=m$.
\end{proof}

\subsection{Four sites}

\begin{theorem}\label{fourdiag}
On the plane with two odd coordinates the alternants generate the whole ideal of assignments to at most $d$ sites for $d\le4$. For arbitrary $d$, a Schur functor of the row variables contributing to the quotient of the ideal by the alternants must have
\[
                 \lambda_3=\lambda_4=2,\qquad 4\le\ell(\lambda)<d.
\]
\end{theorem}
\begin{proof}
First let the rows range over an ordinary vector space. In any fixed degree the kernel of evaluation on all assignments, modulo the ideal of the $(d+1)$-slot alternants, is a polynomial functor. We can evaluate this quotient on two even and two odd rows. Indeed, in degree $D$ take the multilinear part on $D$ rows and tensor over $\C[\Sn_D]$ with the signed tensor power of the row space. This is exact. Substitution acts on the slots, and the generators of the ideal are images of slot antisymmetrizers followed by multiplication, so both constructions commute with this operation.

Thus every Schur constituent contributes all its weights with nonnegative multiplicities. By the two exterior Pieri rules, to obtain a weight one removes two successive vertical strips leaving at most two rows. Their sizes are the odd degrees. This is possible only for $\lambda_3\le2$. Remove one box from every nonempty row, then all remaining boxes below row two. If $\ell(\lambda)\ge d$ the first strip contradicts Corollary~\ref{diag2}. If $\lambda_4\le1$ the second strip has size at most one, again a contradiction.
\end{proof}

\section{Vandermonde generation in four gradings}\label{sec:curves}

Fix $p+f<n$ and set $m=n-p$. Introduce the polynomials
\begin{equation}\label{curveletters}
 a(T)=\sum_{r=1}^{m-1}a_r T^r,\qquad
 \beta(T)=\sum_{r=1}^{m-1}\beta_r T^r,\qquad
 \alpha(T)=\sum_{r=1}^{n-1}\alpha_r T^r .
\end{equation}
The $a_r$ commute and all the $\alpha_r,\beta_r$ anticommute. Write $B_n(c)$ for the quotient on $x,\theta$ alone, with all the corresponding weighted moments, and use $B_n(c)_p$ for its degree in $\theta$.

\begin{theorem}\label{curvetest}
Both arrows in the following substitution are injective on the indicated components:
\[
 R_n(c)_{p,f}\ \longrightarrow\ B_n(c)_p[a_1,\ldots,a_{m-1}]\otimes\bw(\beta_1,\ldots,\beta_{m-1})
 \ \longrightarrow\ C_n(c)[a_1,\ldots,a_{m-1}]\otimes\bw(\alpha,\beta).
\]
The first sends $y_i,\phi_i$ to $a(x_i),\beta(x_i)$. The second sends $x_i,\theta_i$ to $z_i,\alpha(z_i)$.
\end{theorem}
The equations go to zero by substitution. Indeed the one-row weighted powers above $n$ belong to the ideal of the first $n$, by the recurrence with polynomial $\prod_i(T-z_i)$. The hard implication is that simultaneous vanishing of the coefficients forces membership in the original moment ideal.

\subsection{The local cohomology group in the lowest possible degree}
Write $\mathfrak o_m$ for the site-origin ideal in the ring of symmetric functions of $m$ plane points. We use cohomological indexing. For local cohomology of a complex the column filtration gives
\begin{equation}\label{edgess}
 E_1^{i,l}=H^l_{\mathfrak o_m}(K_m^i)\quad\Longrightarrow\quad H^{i+l}(K_m),
\end{equation}
by Lemma~\ref{coreacyc}. For a term with $k$ free sites, $j$ arguments and Koszul degree $-b$ the estimates there say
\[
  i=-j-b,\qquad j\le m-k-1,\quad b\le2,\qquad l\ge m+1+k .
\]
Thus $i+l\ge 2k$. The only position in total degree zero is $(-m-1,m+1)$, with $j=m-1,k=0,b=2$. It is in the leftmost column, so no differential can enter it. Suppressing the top Koszul generator gives a natural injection
\begin{equation}\label{edgemap}
 H^0(K_m)\ \lhook\joinrel\longrightarrow\ H^{m+1}_{\mathfrak o_m}(U_{m-1,0}).
\end{equation}

We will compare this map with a complex on the line. Write $D_x(d,L)$ for the presentation \eqref{basic} on labels $L$ with coefficient algebra $\C[x]$. It is the part of $D(d,L)$ of degree zero in $y,\phi$. It can also be realized by the covariants of Lemma~\ref{fft} with one matrix and no exterior inputs. For a moment retain two constant terms and write $\widetilde a=a_0+a$ and $\widetilde\beta=\beta_0+\beta$. Give all the new parameters trivial site action. Regard the line module with these parameters as a module over the plane site ring by taking the sites to be $(X_i,\widetilde a(X_i))$. The radical of the extended origin ideal cuts out all $X_i=0$ and $a_0=0$. We use the same support subscript for this pullback.

\begin{lemma}\label{chartinject}
For $m\ge2$ and any label set $L$, substitution at the marked coordinates
\[
       y_i=\widetilde a(x_i),\qquad \phi_i=\widetilde\beta(x_i)
\]
induces an injection on $H^{m+1}_{\mathfrak o_m}$ from $D(m,L)$ to $D_x(m,L)$ with these parameters adjoined.
\end{lemma}
\begin{proof}
First reduce to the degree-zero step of the filtration \eqref{fil}, in each fixed $\phi$-degree $f$. On the step indexed by $k>0$, put $d=m-k$. For $d>0$ the inverse image of the origin in $\Comm_d\times\C^d$ is the commuting nilpotent locus times the vector space. Its codimension is $d+1$, since the two matrix varieties have dimensions $d^2+d$ and $d^2-1$ \cite{MT,Bar}. The $k$ free plane points add $2k$. Cohen--Macaulayness \cite{SY} gives vanishing below $m+1+k$. This computation passes to covariants since the support equations are invariant and the invariant functor is exact on the \v Cech complex. At $d=0$ the bound is $2m$. Thus every positive step has zero local cohomology in degrees $m$ and $m+1$. Inclusion of the degree-zero step
$K(m,L,f)$ induces an isomorphism in degree $m+1$.

Before taking covariants let
\[
          u=\det(v,Xv,\ldots,X^{m-1}v).
\]
The support on the commuting scheme with its vector is irreducible by Baranovsky's theorem \cite{Bar}, and $u$ is nonzero somewhere on it. Take $X$ regular nilpotent, $Y=0$ and $v$ cyclic. Its intersection with $u=0$ therefore has codimension at least $m+2$ in the ambient scheme. The support exact sequence and Cohen--Macaulayness give an injection on local cohomology in degree $m+1$ upon restriction to $u\ne0$. The open set is stable under change of basis. We may now take covariants, since the \v Cech localizations in the support equations commute with taking invariants.

On this open set there is an isomorphism of schemes
\[
   (X,Y,v)\ \longleftrightarrow\ (X,v,a_0,\ldots,a_{m-1}),\qquad
                 Y=\widetilde a(X).
\]
Indeed, expand $Yv$ in the cyclic basis. Commutation determines $Y$ on the entire basis. The coefficients are regular with $u$ inverted. The dual exterior input of a covariant is identified with a polynomial of exterior degree $f$ in $\beta_0,\ldots,\beta_{m-1}$ by evaluation on the universal odd vector $\widetilde\beta(X)v$. Explicitly a covector $l$ goes to $\sum_r l(X^rv)\beta_r$, and we take the exterior power. This too is an isomorphism since the matrix has determinant $u$.

On a generator $F[T]\phi_J$ with $T\cap J=\varnothing$, the slots of $J$ now carry $\widetilde\beta(X)v$ in place of the exterior input. These are exactly the slots supplied by multiplying the one-matrix tensor for $[T]$ by $\prod_{i\in J}\widetilde\beta(x_i)$. The other marked variables act through $X,\widetilde a(X)$. Thus the injective restriction just proved factors through the substitution in the lemma and then restriction of the one-matrix covariants to $u\ne0$. The same factorization holds on each localization in the support equations. It proves the lemma.
\end{proof}

\subsection{Comparison with the complex on the line}
Form $K_m^x$ by the same construction as $K_m$ on $\C[x]$, with just the coordinate Koszul equation $x_*$. Adjoin $a_0,\ldots,a_{m-1}$ and $\beta_1,\ldots,\beta_{m-1}$, and include the second Koszul equation $\widetilde a(x_*)$. Denote this complex by $K'$. It has cohomology supported on the pullback of the origin. In fact $K_m^x$ is the summand of $K_m$ of weight zero in $y,\phi$, counting the Koszul generator for $y_*$ with weight one in $y$. Its cohomology is supported at the line origin by Lemma~\ref{coreacyc}, using the elementary symmetric polynomials in the site $X$ coordinates. The two equations of $K'$ are equivalent by a triangular change to $x_*,a_0$.

Use the following map of complexes, on the active and free sites alike:
\begin{equation}\label{centredcurve}
      y_i\longmapsto \widetilde a(x_i),\qquad
      \phi_i\longmapsto \beta(x_i)-\beta(x_*).
\end{equation}
Here $x_*$ is a core coordinate even when the argument lies at a free site. The two operations of evaluation and deletion commute with this substitution, since the distinguished label remains active. The map respects the Koszul generators in the original order.

At the leftmost term the map induced by \eqref{centredcurve} on $H^{m+1}_{\mathfrak o_m}$ is injective. Indeed, use the splitting of the quotient by $\phi_*$ given by replacing all odd coordinates by their differences from $\phi_*$. This identifies the quotient with the submodule invariant under simultaneous odd translation. The substitution in Lemma~\ref{chartinject} on this summand is independent of $\beta_0$ and gives precisely \eqref{centredcurve}. The alternation and the projection to $\ker\iota_*$ commute with it. These are split summands over the site ring, so the injection restricts to them. At $m=1$, all labels have the same coordinates by \eqref{basic}. The odd quotient removes that one odd variable and the map is simply the change $y_*\mapsto a_0$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex]
\definecolor{deep}{HTML}{154766}
\definecolor{clay}{HTML}{A14B20}
\foreach \j in {0,1,2,3,4,5}{
 \foreach \l in {0,1,2,3}{
 \fill[deep!61] (.58*\j,.49*\l) circle (1.65pt);
 }}
\draw[->,thin] (-.28,-.27)--(3.35,-.27) node[right] {$i$};
\draw[->,thin] (-.28,-.27)--(-.28,1.91) node[above] {$l$};
\node[below] at (0,-.27) {$-5$};
\node[below] at (2.9,-.27) {$0$};
\node[left] at (-.28,0) {$5$};
\node[left] at (-.28,1.47) {$8$};
\draw[clay,thick] (-.43,.36)--(.43,-.36);
\filldraw[clay] (0,0) circle (3.25pt);
\node[clay,anchor=west] at (.47,2.02) {$i+l=0$};
\draw[clay,->] (.66,1.81) to[out=205,in=85] (-.05,.13);
\node[align=center] at (1.48,-1.14) {Possible terms for $m=4$};
\draw[gray!50] (4.1,-1.39)--(4.1,2.32);
\node (t) at (6.14,1.73) {$H^0(K_m)$};
\node (b) at (6.14,-.44) {$H^0(K')$};
\node (r) at (11.15,1.73) {$H^{m+1}_{\mathfrak o_m}(U_{m-1,0})$};
\node (s) at (11.15,-.44) {$H^{m+1}_{\mathfrak o_m}(U'_{m-1,0})$};
\draw[->,deep,thick] (t)--node[above]{\eqref{edgemap}}(r);
\draw[->,deep,thick] (b)--node[below]{edge map}(s);
\draw[->,clay,thick] (t)--node[left]{\eqref{centredcurve}}(b);
\draw[->,clay,thick] (r)--node[right]{\ref{chartinject}}(s);
\node[align=center] at (8.75,-1.15) {Restriction to a cyclic basis detects the right arrow.};
\end{tikzpicture}
\caption{On the left the axes show the complex degree and the local cohomology degree. The corner is the sole possible contribution to total degree zero. On the right $U'_{m-1,0}$ denotes the corresponding term on the line. Injectivity across the top and down the right forces injectivity down the left.}
\label{fig:corner}
\end{figure}

Apply the same \v Cech complex on the plane site ring to both sides. A complex supported at the origin is recovered by this operation because localization at any positive support generator kills its cohomology. The edge maps are natural, as one also sees by projecting the total \v Cech complex to its leftmost column. Figure~\ref{fig:corner} and \eqref{edgemap} now give injectivity on $H^0$. No degeneration at the first page is needed.

In degree zero $x_*=a_0=0$. Lemma~\ref{corequot} identifies the map with the substitutions into $B_n(c)$ in the two consecutive degrees $p,p+1$, with the free parameters of \eqref{curveletters} other than $\alpha$. Indeed the map fixes all $\theta_i$ and their weighted mean, so it preserves both summands. This proves the first injection of Theorem~\ref{curvetest}.

\subsection{Divided differences for one even and one odd row}
The one-even, one-odd theorem at unit weights is due to Rhoades and Wilson \cite{RW}. We give the calculation with arbitrary weights. It also gives a filtration by complete intersections. Use $z_i$ for the even coordinates in both rings. Write $I_c=(\sum_i c_i z_i^r:1\le r\le n)$ and $P=\C[z_1,\ldots,z_n]$. The only common zero is the origin. Indeed, group the nonzero values of the $z_i$ and use Vandermonde inversion, as in Theorem~\ref{flat}. Thus the generators are a regular sequence.

Order the $p$-subsets $S$ lexicographically by their increasing lists. For $s\in S$ put
\[
 B_s=\prod_{i<s,\ i\notin S}(z_s-z_i),\quad
 g_s(T)=T\prod_{j>s}(T-z_j),\quad
 G_S=\prod_{s\in S} g_s(z_s),\quad h_i=i-|S\cap[i]|.
\]

\begin{lemma}\label{weightedcolon}
In the filtration of $B_n(c)_p$ by final segments of these supports, the coefficient ring at $\theta_S$ is $P/(I_c:G_S)$. It is zero if $1\in S$. Otherwise it is a complete intersection with equation degrees $h_1,\ldots,h_n$. The substitution $\theta_i=\alpha(z_i)$ detects this filtration.
\end{lemma}
\begin{proof}
First we compute the colon. The coefficients of
\[
   F(T)=\sum_i c_i z_i\prod_{j\ne i}(T-z_j)
\]
generate $I_c$ by expanding $F(T)/\prod_i(T-z_i)$ at infinity. Write $S=\{s_1<\cdots<s_p\}$ and $S_a=\{s_1,\ldots,s_a\}$. Divide successively by $T-z_{s_1},\ldots,T-z_{s_p}$, retaining each scalar remainder and the coefficients of the final quotient. This is an invertible change of generators over $P$. The $a$th remainder is
\begin{equation}\label{divided}
  F[z_{s_1},\ldots,z_{s_a}]
   =\sum_{i\in S_a}c_i z_i\prod_{l\notin S_a}(z_i-z_l).
\end{equation}
Indeed over the fraction field this is the interpolation formula, and both sides are polynomials. The final $n-p$ coefficients have degrees $1,\ldots,n-p$.

In increasing order of $a$, replace the $a$th remainder by $B_{s_a}$. Modulo the already replaced equations the right side of \eqref{divided} is $c_{s_a}g_{s_a}(z_{s_a})B_{s_a}$. Every earlier term contains the corresponding $B_i$. At each step this replacement takes the colon by $g_{s_a}(z_{s_a})$. Indeed, modulo the other $n-1$ equations the product is a nonzerodivisor, so we can cancel its first factor. The new ideal contains the previous one and is again a homogeneous parameter ideal unless it is the unit ideal. Thus the induction continues. The unit occurs for $s_1=1$. Otherwise the new degrees at the marked indices are $h_s$ and the other degrees are $1,\ldots,n-p$.

For the upper bound on the coefficient ring, use the mixed moment with polynomial $\prod_{i<s,\ i\notin S}(T-z_i)$ and multiply it by $\theta_{S\setminus s}$. Earlier labels either give zero in the product or repeat an odd factor. This gives $B_s\theta_S=0$ modulo later supports. The final $n-p$ coefficients were already in $I_c$.

For the reverse bound suppose $1\notin S$. In the substituted expression replace $\alpha(T)$ by $\sum_{s\in S}\eta_s g_s(T)$ for new odd parameters $\eta_s$. This is allowed over $C_n(c)$ since $\deg g_s\le n-1$. The coefficient of $\prod_{s\in S}\eta_s$ on support $S$ is $G_S$ by triangularity. On a later support it vanishes. In fact matching the first $a$ polynomials requires at least $a$ labels at most $s_a$, which fails at the first differing index. Thus the first surviving coefficient is tested modulo precisely the colon computed above. Successive elimination proves the assertion, including $p=0$ with empty products.
\end{proof}

Lemma~\ref{weightedcolon} proves the second injection of Theorem~\ref{curvetest}. In particular the contribution of $S$ to the one-row Hilbert series is $\prod_{i=1}^n[h_i]_q$, with $[0]_q=0$.

\subsection{The operators and their orders}
\begin{proof}[Proof of the spanning assertion of Theorem~\ref{generate}]
The Hilbert series of $C_n(c)$ is $\prod_{i=1}^n[i]_q$. The perfect multiplication pairing of this graded Artinian complete intersection identifies the dual of the quotient with all the derivatives of $D_c$. For unit weights a symmetric differential operator of positive degree kills the Vandermonde, since a nonzero alternating polynomial has degree at least $N_0$.

Pair the output of Theorem~\ref{curvetest} with all these derivatives and take coefficients of the parameters. Transposition of $y_i\mapsto a(z_i)$ gives the powers of $E_{y,r}$ divided by the corresponding factorials. In detail, the coefficient of $a^b$ on a monomial $y^d$ sums over nonnegative arrays of row sums $d_i$ and column sums $b_r$, with coefficients $\prod_i d_i!/\prod_{i,r}d_{ir}!$. This is precisely the expansion of $\prod_r E_{y,r}^{b_r}/b_r!$ under the differential pairing. The odd substitutions give minors of the powers of $z_i$ by exterior multiplication, hence the ordered products of odd operators up to a fixed sign. These operations commute with $x$-derivatives. The full family of functionals therefore has common kernel the moment ideal, proving \eqref{span}.
\end{proof}

\begin{proposition}\label{orders}
For unit weights and $p+f<n$, the following are necessary bounds for an injective substitution of the form \eqref{curveletters}. Denote the allowed orders of $a,\alpha,\beta$ by $L,A,B$, counting an unused odd polynomial as order zero. Then
\begin{align*}
 A&\ge n-f-1\quad (p>0),& B&\ge n-p-1\quad(f>0),\\
 \max(A,B)&\ge n-1\quad(p+f>0),&
 L&\ge n-\max(p,f)-1 .
\end{align*}
Consequently the bounds of \eqref{span} are coordinatewise sharp for $p\ge f$.
\end{proposition}
\begin{proof}
Put $\Delta_H(z)=\prod_{i,j\in H,\ i<j}(z_j-z_i)$. Determinants below have labels down the rows and the listed functions down successive columns. Use the ordinary signed permutation sum with factors in column order, so repeated odd columns are allowed. On substitution, $b$ copies of one odd column give $b!$ times the corresponding minor for each increasing list of distinct powers.

On all $n$ labels take the columns
\[
       1,x,\ldots,x^{n-p-f-1},\quad
       \underbrace{\theta,\ldots,\theta}_{p},\quad
       \underbrace{\phi,\ldots,\phi}_{f}.
\]
Choosing the next $f$ powers for $\phi$ and the last $p$ for $\theta$ gives a multiple of $\Delta_{[n]}$, nonzero in $C_n$. If both orders are below $n-1$, every resulting determinant has a repeated column. This proves the maximum bound.

Write $H=[m]$ and $S=[n]\setminus H$. For $f>0$ take the determinant on $H$ with columns $1,x,\ldots,x^{m-f-1}$ and $f$ copies of $\phi$, times $\theta_S$. If $B<m-1$ it vanishes on substitution. Taking the next $f$ powers and using the first $p$ positive powers for $\theta$ gives a nonzero multiple of
\[
                W=\Delta_H\Delta_S\prod_{s\in S}z_s .
\]
Indeed multiply by $\prod_{s\in S}z_s^{m-1}$ and alternate on all labels. The answer is a nonzero multiple of $\Delta_{[n]}$ by Laplace expansion. This proves the bound on $B$, and exchange gives the bound on $A$.

For the last assertion assume $p\ge f$ and $m\ge2$. Choose $F\subseteq S$ of size $f$. Take the determinant on $H$ with columns $1,x,\ldots,x^{m-2},y$ and multiply it by $\theta_S\phi_F$. It vanishes for $L<m-1$. Using $a_{m-1}$ and the lowest positive powers of both odd parameters gives, up to a nonzero scalar,
\[
                W\,g(z_F),\qquad g(z_F)=\Delta_F(z)\prod_{i\in F}z_i .
\]
Multiply this by $(\prod_{s\in S}z_s^{m-1})g(z_F^{-1})$, a polynomial since $f\le m-1$. The result is homogeneous of degree $N_0$. The coefficient of $\Delta_{[n]}$ after alternation is nonzero. To see this, the powers on $H$ use $0,\ldots,m-1$, so on $S$ we need $m,\ldots,n-1$ in some order. The signed sum of these coefficients is, up to a common nonzero factor,
\[
   \ct_{z_S}\,\Delta_S(z)\Delta_S(z^{-1})g(z_F)g(z_F^{-1}).
\]
On the unit torus this constant term is the integral of $|\Delta_S g|^2$ with respect to normalized Haar measure and is positive. The alternating polynomial survives in $C_n$, proving the last assertion. Empty sets use the value one.
\end{proof}

\subsection{Ordinary row shapes and the alternating component}
\begin{proof}[Completion of the proof of Theorem~\ref{generate}]
Take the natural substitution from an arbitrary row space $V$ to $C_n(c)\otimes\Sym(V\otimes\C^{n-1})$ given on the copy of $w\in V$ at label $i$ by
\[
             w(i)\longmapsto\sum_{r=1}^{n-1}z_i^r(w\otimes e_r).
\]
It kills the weighted equations. In each degree its kernel on the quotient is a polynomial functor, and signed evaluation is exact as in Corollary~\ref{rowall}. On two even and two odd rows we may specialize the first even polynomial to $T$ and the other three to \eqref{curveletters} in each bidegree. Theorem~\ref{curvetest} gives injectivity for $p+f<n$. For $p+f\ge n$ eliminate the two weighted linear moments. The mixed quadratic moment is a symplectic form on the two remaining copies of the $(n-1)$-dimensional space, since $\sum c_i\ne0$ and all $c_i\ne0$. Its multiples exhaust exterior degrees at least $n$ by the linear Lefschetz theorem. Hence the kernel has no Schur constituent with $\lambda_3\le2$.

The transpose of this natural substitution is realized by applying higher polarizations from a distinguished variable into fresh rows and then evaluating the distinguished variable at zero after differentiation. For a fixed homogeneous input degree this evaluation is obtained by keeping the terms of degree zero in the distinguished variable. Equivalently, use derivatives of precisely its remaining degree in \eqref{span}. Every such polynomial belongs to the operator module, and the defining moment equations annihilate that module. One may also work entirely in the prescribed ordinary rows. Fix an original row $x$. If substitution with that row fixed to $z$ and arbitrary polynomials of positive order for the other rows kills an element, the natural substitution kills it too. Indeed when the first row is $h(z)$ with invertible linear coefficient, compose the other polynomials with the inverse series of $h$ and then apply the endomorphism $z_i\mapsto h(z_i)$ of $C_n(c)$. It exists by the power equations. Nilpotence makes the series finite, and this open set of coefficients is dense. Transposition with $x$ fixed now uses only operators from $x$ to the other rows.

To check preservation of the harmonic space, commute a moment differential operator past a higher polarization. The commutator is the moment with the target variable differentiated once and the source variable raised by the order of the polarization. It still has positive degree. This proves the assertion on ordinary rows.

At unit weights write $D$ for the difference between the stable alternating characters of all harmonics and of the Vandermonde module, in the row alphabet. It is Schur positive by inclusion. By the hook-component identities for both modules \cite[\S6]{V}, $e_j^\perp D$ is their difference at label $(j+1,1^{n-1-j})$ for $0\le j<n$. If $s_\lambda$ occurs in $D$ and $\lambda_3=3$, remove the last box of every row of length three from the third row onwards. This is a vertical strip and leaves a partition $\rho$ with $\rho_3\le2$. The number $j$ of removed boxes is at most $n-1$ because the linear moments leave only $n-1$ independent columns. By Pieri, $s_\rho$ occurs in $e_j^\perp D$, contradicting generation on that label. The other cases were already proved. Equivalently, the alternating component on two even and three odd rows is generated in every multidegree.
\end{proof}

\subsection{Three exterior rows without ordinary derivatives}
We give the operators explicitly in the alternating component. Take unit weights, add a third odd row $\psi$ and let $j$ denote its degree. The sign comparison for two even rows and one odd row is due to Gonz\'alez, Lentfer and Mularczyk \cite[Theorem 4.21]{GLM}. The hook identities of \cite[\S\S6--7]{V} compute the character on adding a further odd row. Here we give the operators with their order bounds.

\begin{corollary}\label{signextra}
Put $m=n-p$. If $p+f<n$ and $0\le j<n$, the alternating harmonics in degrees $p,f,j$ are spanned by
\[
     \prod_{r=1}^{m-1} E_{y,r}^{b_r}
     \prod_{r\in I} E_{\theta,r}
     \prod_{r\in J} E_{\phi,r}
     \prod_{r\in K} E_{\psi,r}\,\Delta_{[n]}(x),
 \qquad
 \begin{gathered}
  I,K\subseteq[n-1],\quad J\subseteq[m-1],\\
  |I|=p,\quad |J|=f,\quad |K|=j .
 \end{gathered}
\]
One may permute the exterior rows before applying the formula. With the Hall scalar product, the Hilbert series of this span is
\[
  \left\langle\Theta_{e_p}\Theta_{e_f}\nabla e_{n-p-f},
                        s_{(j+1,1^{n-j-1})}\right\rangle.
\]
The space is zero if any pair of exterior degrees sums to at least $n$.
\end{corollary}
\begin{proof}
Let $W=\C^n/\C\one$ with the self-duality induced by the standard scalar product on $\one^\perp$. Before imposing mixed moments with $\psi$, the quotient in question is $(R_n)_{p,f}\otimes\bw^j W$, where we have imposed $\sum\psi_i=0$. By Theorem~\ref{curvetest} its alternating part injects coefficientwise into copies of
\[
                   (C_n\otimes\bw^j W)^{\sgn}.
\]
Here the parameters for the first three substitutions carry trivial label action.

In this last space substitute $\psi_i=\sum_{r=1}^{n-1}\gamma_r z_i^r$ with new odd parameters. Each coefficient of the result is alternating in $C_n$, hence a multiple of the top Vandermonde class. These coefficients separate the space. Indeed, the perfect pairing in $C_n$ with values in its sign socle, together with the scalar product on $\bw^j W$, pairs this alternating space perfectly with $(C_n\otimes\bw^j W)^{\Sn_n}$. The latter is spanned by products of $j$ sums $\sum_i z_i^r\psi_i$, $1\le r<n$. To see this, lift by averaging to polynomials and expand orbit sums by inclusion and exclusion on coincident indices. All positive pure sums and the constant exterior sum vanish, and $z_i^n=0$. The pairings against the displayed products are precisely the coefficients of $\gamma$ just used, up to the choice of order. This proves the claim.

The combined substitution kills every mixed moment with $\psi$, since it sends it to a sum of positive power sums. Thus passage to the full quotient preserves the entire alternating part. Its series is the hook coefficient in the statement because $\sgn\otimes\bw^j W\simeq S^{(j+1,1^{n-j-1})}$. Transpose the combined substitution as in \eqref{span}. Only the top pairing is needed and all the displayed operators commute with the label action. This proves the span without any ordinary derivatives. The vanishing follows by first taking the indicated pair as the two odd rows in Theorem~\ref{full}.
\end{proof}
\subsection{A coefficient that recovers the ordinary alternating harmonics}
Write $\mathcal A_k$ for the alternating diagonal harmonics on two ordinary rows and $k$ labels. Their Hilbert series is the $q,t$-Catalan polynomial $\langle\nabla e_k,e_k\rangle$.

\begin{theorem}\label{catalan}
Partition $[2k+1]$ as $A\sqcup B\sqcup\{o\}$ with $|A|=|B|=k\ge1$. On two even and three odd rows take the alternating harmonics of exterior degrees $(k,k,k)$. The map
\[
                  F\longmapsto [\theta_A\phi_A\psi_B]F
\]
is a bigraded isomorphism onto $\mathcal A_k$ on the labels $A$. In particular the coefficient is independent of the even coordinates outside $A$. The map intertwines the higher polarizations between the two even rows.
\end{theorem}
\begin{proof}
Apply the three strings of odd polarizations of orders $1,\ldots,k$ to $\Delta_{[2k+1]}(x)$ and call the result $F_0$. It is alternating and harmonic. Its even degree is
$\binom{2k+1}2-3\binom{k+1}2=\binom k2$. The indicated coefficient alternates on $A$ because its two exterior products on $A$ have the same sign. By degree it is a scalar multiple of $\Delta_A(x)$.

To see that the scalar is nonzero, pair with $\Delta_A$. Writing $z_H=\prod_{i\in H}z_i$ in the next display, the scalar is nonzero precisely when the full alternation of
\[
               z_A^2\Delta_A(z)^3\,z_B\Delta_B(z)
\]
is nonzero. This follows by expanding the three odd determinants and transposing their derivatives. The label $o$ uses exponent zero and $B$ uses $1,\ldots,k$. On $A$ the required exponents are $k+1,\ldots,2k$. After the factor $z_A^2$ is removed the signed coefficient is the constant term of
\[
             z_A^{-(k-1)}\Delta_A(z)^3\Delta_A(z^{-1}).
\]
Up to sign its integrand on the unit torus is $|\Delta_A(z)|^4$, so this coefficient is nonzero.

Apply any product of $E_{y,r}$ to $F_0$. Coefficient extraction gives that same product on $A$ applied to a fixed nonzero multiple of $\Delta_A$. These images span $\mathcal A_k$. Indeed, take $p=f=0$ in Theorem~\ref{generate} and alternate. Every positive-order derivative averages to a symmetric differential operator of positive degree on the Vandermonde and therefore gives zero. Thus the indicated coefficient maps this subspace onto $\mathcal A_k$.

It suffices to compare total dimensions. The hook coefficient of Corollary~\ref{signextra} here is
\[
    \left\langle\Theta_{e_k} e_{k+1},s_{(k+1,1^k)}\right\rangle
      =\left\langle\Delta_{h_k} e_{k+1},h_{k+1}\right\rangle.
\]
For the first expression use $\Theta_{e_k}\nabla e_1=e_{k+1}$ by \cite[Theorem 3.1]{DIV}. For the equality expand the hook as $\sum_{i=0}^k(-1)^{k-i}h_i e_{2k+1-i}$. By \cite[Lemma 6.1]{DIV} moving $\Theta_{e_k}$ across each test replaces $e_{2k+1-i}$ by $e_{k+1-i}$ and applies $\Delta_{h_k}$ to the input. The new sum is $h_{k+1}$. At $q=t=1$, \cite[Theorem B(ii)]{H} gives
\[
         \frac{h_k[1^{k+1}]}{k+1}
           =\frac1{k+1}\binom{2k}k=\dim\mathcal A_k,
\]
where $1^{k+1}$ denotes $k+1$ letters equal to one. The last dimension is the ordinary Catalan specialization \cite{Ha}. This proves that the subspace generated from $F_0$ is the entire source and the coefficient map is bijective. Its values depend only on labels in $A$, so polarizations acting on the other labels contribute zero to the extracted coefficient.
\end{proof}

In particular any presentation of $\mathcal A_k$ by the operators $E_{y,r}$ on $\Delta_A$ gives the identical relations on $F_0$. One can fix all three strings of odd orders in this component and use only orders $1,\ldots,k-1$ for $y$.

\section{Rigidity at every exterior order}\label{sec:allweights}

Fix $n\ge4$, a nonresonant list $c$ as in Theorem~\ref{full}, at least one ordinary row $X$ and any finite number of exterior rows. For each subset $I$ of the exterior rows take a list $w_I$, with $w_\varnothing=c$. The relations are
\begin{equation}\label{allweighteq}
 \sum_i w_{I,i}\theta_{I,i} h(X_i)=0,\qquad
 \theta_{I,i}=\prod_{j\in I}^{\nearrow}\theta_{j,i} .
\end{equation}
Here $h$ ranges over monomials, omitting $1$ only for $I=\varnothing$. The comparison uses the \emph{same} $c$ on every subset. Put
\[
    p_j(b)=\sum_i b_i z_i^j,\qquad p_j=p_j(c),\qquad
    J_d=(p_1,\ldots,p_d)\subset\C[z_1,\ldots,z_n].
\]

\begin{maintheorem}\label{allweights}
All multigraded dimensions agree with the comparison quotient if and only if every singleton entry is nonzero and the following tests hold for
$u_{I,i}=w_{I,i}\prod_{j\in I}c_i/w_{\{j\},i}$:
\[
\begin{array}{ll}
 2\le |I|<n &u_I=\gamma_I c,\qquad \gamma_I\ne0,\\
 |I|=n &p_n(u_I)\equiv \gamma_I p_n\pmod{J_{n-1}},\qquad \gamma_I\ne0,\\
 |I|=k>n &p_k(u_I)\in J_n .
\end{array}
\]
After the indicated scaling of the exterior variables the two ideals then coincide. In particular the isomorphism respects the common stabilizer. At unit ordinary weights the last two tests reduce to a nonzero sum at order $n$ and no condition above $n$.
\end{maintheorem}

The issue below order $n$ is that a change of one moment can preserve the dimension in its first degree simply by replacing one independent relation by another. We use a degree in which the common relation is already a consequence of those on proper subsets. The following proof for $5\le k<n$ uses only exterior variables.

\subsection{Two columns with unequal coefficients}
Work by increasing cardinality of $I$. The singleton and pair tests are those in the proof of Theorem~\ref{rigidity}. They use at most one ordinary row. Rescale to the singleton weights $c$ and suppose all proper subsets of a fixed $I$ give the common ideal. Write $k=|I|$ and $u_{I,i}=c_i v_i$. Set all rows outside $I$ to zero in the exterior grading. For $k\le n$, a zero list fails the comparison in degree one in each of these $k$ rows. Indeed map the letters in row $j$ to $z_i$ times a new odd parameter for that row. The proper relations go to zero modulo $J_{k-1}$, whereas $p_k$ survives by regularity.

\begin{lemma}\label{lastpair}
Suppose $5\le k<n$. In the multidegree
\[
                      (n-k+2,1,\ldots,1)
\]
on the $k$ exterior rows, of ordinary degree zero, every nonconstant $v$ gives strictly smaller dimension than the common list.
\end{lemma}
\begin{proof}
Call the first row $\phi$. Multiply the common last moment by any product of $n-k+1$ distinct $\phi$'s. Only $k-1$ labels remain available. To see that the product is redundant, replace the other $k-1$ rows temporarily by one ordinary variable $y$. On those remaining labels $y_i^{k-1}$ is a combination of the powers $1,y_i,\ldots,y_i^{k-2}$, with common coefficients, by the monic polynomial having those $k-1$ roots. Multiply by $c_i\phi_i$ and the specified product and sum over $i$. Polarize the $k-1$ occurrences of $y$ and put the distinct odd rows in their prescribed order. Each term now uses a moment on a proper subset. Formally one can send $y_i$ to a sum of the odd rows times independent odd parameters and extract their product. This proves the redundancy.

Suppose $v_a\ne v_b$. We will isolate this difference by identifying the commuting coordinates of the two columns. Partition the columns into $k$ nonempty blocks with $\{a,b\}$ one block, denoted by $*$. This is possible since $n\ge k+1$. Give each block $H$ weight $d_H=\sum_{i\in H}c_i$. The new list $d$ is nonresonant. Work in $C_k(d)$ with coordinates $z_H$ and adjoin independent exterior variables. In the remaining $k-1$ rows substitute $\eta_j z_H$ at every $i\in H$. In row $\phi$ impose
\[
       \sum_{i\in H}c_i\phi_i
        =d_H(\alpha_1 z_H+\alpha_2 z_H^2),
\]
taking $|H|-1$ independent odd differences within each block. More explicitly, add arbitrary odd deviations with weighted sum zero to the common value $\alpha_1 z_H+\alpha_2 z_H^2$. In block $*$ use deviations $\xi/c_a,-\xi/c_b$. These substitutions annihilate all proper moments by the weighted power equations.

There are $n-k$ difference variables. Multiply the altered last moment by linear forms giving every difference variable except $\xi$, and by the two weighted averages of $\phi$ on distinct blocks $H,L$. The total number of extra factors is $n-k+1$. Taking the coefficient of all odd parameters, including $\xi,\alpha_1,\alpha_2$, gives, up to sign,
\begin{equation}\label{minorobstruction}
         (v_a-v_b)z_*^{k-1} z_H z_L(z_L-z_H).
\end{equation}
The difference variables are images of linear forms in the original $\phi$'s, obtained by subtracting block averages.

It remains to see that at least one choice of $H,L$ works. In $C_k(d)$, multiplication by $z_*$ has $(k-1)!$ nilpotent Jordan blocks since setting $z_*=0$ gives the weighted coinvariants on $k-1$ labels. Their lengths sum to $k!$, so $z_*^{k-1}\ne0$. By the perfect pairing there is a multiplier of degree
\[
                  \binom k2-(k-1)=\binom{k-1}2>k-1
\]
giving a nonzero product. In this degree the ideal of the cubics $z_Hz_L(z_L-z_H)$ is the whole component. Indeed modulo the cubics all monomials of a given positive degree and support coincide by transferring one power at a time. Here $e=\binom{k-1}2\ge k+1$. For every nonempty support $S$ choose a monomial of degree $e-1$ with that support. Multiplying by $p_1(d)$ expresses its degree-$e$ class in terms of strictly larger supports because $d(S)=\sum_{H\in S}d_H\ne0$. Descending from the full support gives zero. Thus at least one product in \eqref{minorobstruction} survives. The altered relation removes a class in the component where the common relation removes none.
\end{proof}

\subsection{Orders three and four}
For $k=4$ take degree $n-2$ in $\phi$ and degree one in the three other exterior rows. For $k=3$ keep degree $n-2$ in $\phi$ and use two exterior rows and one ordinary row, each once. The same three-slot calculation applies in both cases.

Fix a label $b$, put $z_b=0$, $C=\sum_i c_i$, $s=\sum_i c_i z_i/C$ and $Q=C s(1-s)$. Use functions on nonempty subsets of the other $n-1$ labels, writing $z_i$ for the indicator of membership. Let $V_l$ be spanned by squarefree monomials of degrees $1$ through $l$. Before the last relations the indicated space, up to a volume line, is
\[
                              V_4/Q V_2 .
\]
Here are the details. Absorb $c_i$ into $\phi_i$, remove $\phi_b$ by its sum and use differences from $b$ in the other slots. The original entries in those slots then have the form $z_i-s$. Each product of $n-2$ of the remaining $\phi$'s has a complementary index in the dual basis. A moment containing $\phi$ and one further slot interchanges the complementary index with that slot, as in Section~\ref{sec:rigid}. This gives full symmetry of the four indices. A proper moment containing $\phi$ and two further slots exists in both cases, using the ordinary slot at $k=3$. Subtract the root coordinate in each slot by the lower relations. Its image is $z_i^2z_j-z_i z_j^2$ times an arbitrary linear form. These relations identify degree-four monomials with the same support. Their images under Boolean evaluation are independent, giving $V_4$. Higher common moments with $\phi$ vanish there by the same exchange. A moment without $\phi$ using $l\ge2$ slots gives
\[
             Q\big((1-s)^{l-1}+(-1)^l s^{l-1}\big).
\]
The bracket has degree at most $l-2$, and there is still a complementary index. The pairs already give $QV_2$. This verifies the description and also shows that the common last moments impose nothing further.

For $i,j\ne b$ distinct the changed equations give
\[
 g_{ij}=z_j\big(v_i(z_i-s)^{k-1}-v_b(-s)^{k-1}\big)
          -z_i\big(v_j(z_j-s)^{k-1}-v_b(-s)^{k-1}\big)
\]
at $k=4$, and $z_h g_{ij}$ for every $h\ne b$ at $k=3$, by using the ordinary difference as multiplier. Equality of dimensions makes the indicated functions zero modulo $QV_2$. The function $Q$ is nonzero at every nonempty subset by nonresonance.

For $k=4$, suppose $v_j\ne v_b$. Extend $g_{ij}/Q\in V_2$ by zero at the empty set. It vanishes on $z_i=z_j=0$. Thus on the face $z_i=1,z_j=0$ it has degree at most one in the other indicators. Up to a nonzero scalar it is $s^2/(1-s)$, so $1/(1-s)$ has degree at most one there as well. Complement the other indicators. The reciprocal of
\[
                 A+\sum_{l\notin\{i,j,b\}}c_l x_l,\qquad A=c_j+c_b,
\]
is affine. For any two distinct labels $h,t$ outside $j,b$ choose $i$ outside the four labels. The second difference at zero has numerator $c_hc_t(2A+c_h+c_t)$ over the product of the four denominators. Hence $2A+c_h+c_t=0$ for all pairs among at least three labels. Each of their weights equals $-A$, contradicting nonresonance.

For $k=3$, $g_{ij}/Q$ extends affinely across the empty set. Indeed if $F$ is any extension then $z_h F\in V_2$ for every $h$. Its multilinear coefficients give $F_S+F_{S\setminus h}=0$ for $h\in S$, $|S|>2$. Descending from the full set shows that all degrees at least two can be removed by subtracting a multiple of $\prod_{h\ne b}(1-z_h)$. Compare the $z_t$ differences on the faces $(z_i,z_j)=(1,0),(0,1)$ with all other coordinates initially zero. This gives
\[
 (v_j-v_b)D_i+(v_i-v_b)D_j=0,\qquad
 D_i=\frac{c_t}{(C-c_i)(C-c_i-c_t)} .
\]
For $n\ge5$ fix $b,t$. At least three numbers $(v_i-v_b)/D_i$ are pairwise negatives, hence all zero. Varying $t$ proves constancy. For $n=4$ a repeated value forces constancy by the same equations. Otherwise cycle the root among the three labels outside $t$. Eliminating the two nonzero differences gives $\sum_{i\ne t}1/D_i=0$. Multiplication by $c_t$ gives $C^2+\sum_i c_i^2-2c_t^2=0$. All squares agree, and nonresonance excludes opposite weights. Equal weights contradict the last equation.

\subsection{The last essential order}
\begin{proof}[Completion of the proof of Theorem~\ref{allweights}]
At $k=n$ use the $n$ distinct exterior rows once each, ordered by row. Identify the symmetric part of these slots with degree $n$ in one letter $z$, retaining one ordinary letter $x$ in degree one. Averaging over the slots, with the signs removed by ordering the factors, is exact. The new relations lie in this symmetric part since every exterior slot is used at the same column. Before them the equations on this part are
\[
            p_1,\ldots,p_{n-1},\qquad
            q_j=\sum_i c_i x_i z_i^j\quad(0\le j<n).
\]
Indeed each indicated product can be lifted by distributing the $z$ slots and averaging. The common $q_n$ follows by the characteristic polynomial $P(T)=\prod_i(T-z_i)$. Testing $P(T)/(T-z_i)$ against the $q$ equations gives $c_i x_iP'(z_i)=0$. Testing $TP(T)/(T-z_i)$ against the power sums gives $p_n=c_i z_i P'(z_i)$ modulo $J_{n-1}$. Thus $x_i p_n=0$ for each $i$, so again the common last equations remove nothing in this degree.

Equality forces $x_i p_n(u_I)=0$ there. Setting $x=z$ gives $z_i p_n(u_I)=0$ in $C_n(c)$ for every $i$. The socle is in degree $\binom n2>n$, so $p_n(u_I)\in J_n$. Its image modulo $J_{n-1}$ must be nonzero by comparison in ordinary degree zero. This proves the middle test. For $k>n$ the characteristic polynomial gives $J_{k-1}=J_n$ and $p_k\in J_n$. The same symmetric projection in ordinary degree zero gives the last test.

Conversely polarize each polynomial identity into distinct slots. Products involving lower moments then use proper subsets, so the equations with $h=1$ generate the same ideal modulo the preceding ones. To obtain any multiplier $h$, replace one chosen odd row at each label $i$ by itself times $h(X_i)$. This preserves the preceding ideal. Induction proves equality of the normalized ideals. At unit weights Newton's identities give $z_i^n=p_n/n$ modulo $J_{n-1}$ and $z_i^n=0$ modulo $J_n$, proving the last assertion.
\end{proof}

\subsection*{Open question}
Does the restriction of the character to the stabilizer of the weights in Theorem~\ref{full} hold for every ordinary row partition, without the bound on its third part?

\end{document}